\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[margin=2.7cm]{geometry}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{orcidlink}

\hypersetup{pdfauthor={Mohan Kolli},pdftitle={Sharp Lieb--Oxford and free-energy bounds for the one-dimensional log gas}}

\newcommand{\proofhead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\code}[1]{\texttt{\small\detokenize{#1}}}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}
\setlist[enumerate,1]{label=\textup{(\alph*)},leftmargin=2.2em}

\newcommand{\R}{\mathbb R}\newcommand{\T}{\mathbb T}\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}\newcommand{\Disc}{\mathbb D}\newcommand{\HH}{\mathbb H}
\newcommand{\X}{\mathbb X}\newcommand{\E}{\mathbb E}\newcommand{\PP}{\mathbb P}
\newcommand{\Sph}{\mathbb S}
\newcommand{\dd}{\,\mathrm d}\newcommand{\eps}{\varepsilon}
\newcommand{\GG}{\mathcal G}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\re}{Re}\DeclareMathOperator{\im}{Im}
\DeclareMathOperator{\tr}{tr}\DeclareMathOperator{\disc}{disc}\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Ent}{Ent}\DeclareMathOperator{\ran}{ran}

\title[Sharp Lieb--Oxford and free-energy bounds for the one-dimensional log gas]{Sharp Lieb--Oxford and free-energy bounds\\ for the one-dimensional log gas}
\date{}
\dedicatory{{\upshape{\large Mohan Kolli\,\orcidlink{0009-0008-0270-2045}}\\[3pt]
{\small\href{mailto:mohan@atemporalresearch.org}{\texttt{mohan@atemporalresearch.org}}}\\[3pt]
{\small 27 December 2026}}}

\begin{document}

\begin{abstract}
Write $\ell=-\log d$, where $d$ is Euclidean distance on the line or chordal distance on the circle. For $N$ random points with admissible summed one-particle density $\rho$, we prove the sharp Lieb--Oxford bound
\[
 \E\sum_{i<j}\ell(x_i,x_j)
 \ge \tfrac12\iint\ell(x,y)\rho(x)\rho(y)\dd x\dd y
     -\tfrac12\int\rho\log(2\pi\rho)\dd x .
\] Equality holds precisely for random level sets of finite Blaschke products with uniformly distributed level. When the deficit is small, an exact formula controls both the density and the law of the configuration.

We also determine the sharp free-energy bound for every inverse temperature $\beta>0$. For $N\ge2$ the equality cases change at $\beta=2$. Below two, the particles follow a common conformal image of the circular $\beta$-ensemble. At two, the density may be any sum of $N$ Poisson kernels on the circle or Cauchy densities on the line. A degree identity for analytic polynomials gives monotonicity under Poisson averaging up to and including two. Above two the static bound rules out equality for $N\ge2$. In the supplement we show that for every particle number and $0<\beta<2$ a sufficiently small deficit controls relative entropy after centring. This estimate, the free-energy inequality, its sharp constants and the equality criterion in Poisson coordinates are formalised in Lean. For $N\ge2$ and $0<\beta<2$ the supplement also determines the critical deficit. Such control is possible up to every smaller level, and no single constant works for all centred laws with deficit below the critical one. The critical deficit is the explicit cost of moving one particle away from the others.
\end{abstract}

\maketitle
\markboth{Mohan Kolli}{Mohan Kolli}

\section{Introduction}
Place $N$ equally spaced points on a circle and rotate them together by a uniform angle. Now draw $N$ independent uniform points on the same circle. For the interaction $-\log|e^{ix}-e^{iy}|$ the mean energies are $-\tfrac N2\log N$ and $0$, respectively. Indeed, the squared modulus of the Vandermonde determinant of the roots of unity is $N^N$, and the kernel has mean zero. Yet both laws have the same one-particle density. How low can the energy go if we prescribe only that density?

For the uniform density the rotating polygon is optimal. For a general density the answer has two parts. A Lieb--Oxford inequality bounds the difference between the particle energy and the mean-field energy from below. Here the bound depends only on the entropy and the number of particles. The gap above it splits into a cost for the choice of density and a cost for the coupling. The first vanishes on an explicit family with $N$ parameters in the disk. The second vanishes when a single uniform random variable determines all the points in quantile order.

What becomes of these configurations at positive temperature? At inverse temperature $\beta=2$ the same family of densities gives equality, now with a determinantal law. Below two all $N$ parameters must coincide. Above two sharpness for $N\ge2$ comes from separating the profiles. We describe these regimes in Theorems~\ref{thm:T} and~\ref{thm:one}.

\subsection{Notation}\label{sec:not}
$\X$ denotes either $\R$ or $\T=\R/2\pi\Z$, with Lebesgue measure $\mathrm d x$. The kernel is
\[ \ell(x,y)=-\log|x-y|\quad(\X=\R),\qquad \ell(x,y)=-\log|e^{ix}-e^{iy}|=-\log\bigl|2\sin\tfrac{x-y}2\bigr|\quad(\X=\T). \]
For $x\in\X^N$ put $H_N(x)=\sum_{i<j}\ell(x_i,x_j)$ and $|\Delta(x)|=e^{-H_N(x)}$, the modulus of the Vandermonde determinant.
A \emph{law with density} $\rho$ is a probability measure $P$ on $\X^N$ whose $N$ one-point marginals add up to $\rho\dd x$. No symmetry is assumed.

We call $\rho$ an \emph{admissible density of mass $N$} if $\rho\ge0$, $\int\rho=N$, $\int\rho\log_+\rho<\infty$ and, for $\X=\R$, $\int\rho\log(1+|x|)\dd x<\infty$. As we show in Section~\ref{sec:pre}, the numbers
\[ \Ent(\rho)=\int_\X\rho\log\rho\dd x,\qquad D(\rho)=\iint_{\X^2}\rho(x)\rho(y)\,\ell(x,y)\dd x\dd y \]
are finite, and $\E_PH_N\in(-\infty,\infty]$ is well defined. We write $U^\rho(x)=\int\ell(x,y)\rho(y)\dd y$, and $\Ent(P)=\int_{\X^N} P\log P\dd x\in(-\infty,\infty]$ if $P$ is a probability density on $\X^N$. We put $s\log s=0$ at $s=0$. Fourier coefficients on $\T$ are $\hat g(k)=\frac1{2\pi}\int_\T g(x)e^{-ikx}\dd x$.

\emph{Poisson kernels and Blaschke products.} For $a\in\Disc=\{|z|<1\}$ and $z\in\HH=\{\im z>0\}$ let
\[ p_a(x)=\frac1{2\pi}\frac{1-|a|^2}{|e^{ix}-a|^2}\ \text{ on }\T,\qquad c_z(x)=\frac1\pi\frac{\im z}{|x-z|^2}\ \text{ on }\R .\]
We call $\rho=\sum_{j=1}^Np_{a_j}$, respectively $\rho=\sum_{j=1}^Nc_{z_j}$ (repetitions allowed), a \emph{basic density}, and associate with it the function of modulus one
\[ B(x)=\prod_{j=1}^N\frac{e^{ix}-a_j}{1-\overline{a_j}e^{ix}}\ \text{ on }\T,\qquad B(x)=\prod_{j=1}^N\frac{x-z_j}{x-\overline{z_j}}\ \text{ on }\R . \]
Then $2\pi\rho=\frac{\mathrm d}{\mathrm dx}\arg B>0$. For $|\lambda|=1$ the equation $B(x)=\lambda$ has exactly $N$ solutions in $\X$ (for $\X=\R$ and $\lambda=1$, one of them is the point at infinity).

\emph{Conformal maps.} The Cayley map $x\mapsto2\arctan x$ sends $\R$ to $\T$. The conformal automorphisms of $\Disc$ act on $\T$ and are called M\"obius maps of $\T$.

\subsection{The sharp inequality}

Let $F(x)=\int_0^x\rho$ if $\X=\T$, extended by $F(x+2\pi)=F(x)+N$, and $F(x)=\int_{-\infty}^x\rho$ if $\X=\R$. Let $X(p)=\inf\{x:F(x)\ge p\}$. The \emph{comonotone law} of $\rho$ is the law of $(X(t),X(t+1),\dots,X(t+N-1))$ with $t$ uniform in $(0,1)$. It has density $\rho$. On the circle the choice of origin affects only the labelling of the configuration.

The deficit in the following theorem has two nonnegative terms. On the circle the numbers $N_-(m)$ measure the negative frequencies of $e^{2\pi i m F}$. On the line we use the harmonic extension of this phase. On either space $\GG(P)$ measures the excess variance of particle counts in intervals. We give the precise definitions in Section~\ref{sec:exact}.

\begin{theorem}\label{thm:L}
Let $N\ge1$, let $\rho$ be an admissible density of mass $N$ on $\X=\R$ or $\X=\T$, and let $P$ be a law with density $\rho$.
\begin{enumerate}
\item We have
\begin{equation}\label{eq:L}
\E_PH_N\ \ge\ \frac12D(\rho)-\frac12\Ent(\rho)-\frac N2\log2\pi .
\end{equation}
\item Equality holds if and only if $\rho$ is a basic density and the set $\{x_1,\dots,x_N\}$ has the law of the solution set of $B(x)=\lambda$, where $B$ is the function associated with $\rho$ and $\lambda$ is uniformly distributed on the unit circle.
\item Without any condition on $\rho$ beyond admissibility,
\begin{equation}\label{eq:exact}
\E_PH_N=\frac12D(\rho)-\frac12\Ent(\rho)-\frac N2\log2\pi+\sum_{m\ge1}\frac{N_-(m)}{m^2}+\GG(P),
\end{equation}
where the series converges and $\GG(P)=0$ if and only if $\{x_1,\dots,x_N\}$ has the law of the comonotone configuration.
\end{enumerate}
\end{theorem}

For $N=1$ the left side is $0$ and \eqref{eq:L} is the logarithmic Hardy--Littlewood--Sobolev (HLS) inequality in dimension one, $\int\rho\log\rho+\iint\rho(x)\rho(y)\log|x-y|\ge-\log2\pi$. The constant and the Cauchy equality cases follow by setting $n=1$ in Carlen and Loss \cite[Thm.~1, (7)--(9), p.~94]{CL92}. They also report a similar result of Beckner \cite[p.~92]{CL92}. The constant per particle in \eqref{eq:L} is the same for every $N$. This differs from the kernels $|x|^{-s}$, $0<s<d$, for which the optimal constant for $N$ particles is strictly increasing in $N$ \cite{Ros26}.

\subsection{Free energy at fixed density}
For $\beta>0$ and a probability density $P$ on $\X^N$ with density $\rho$ consider $\beta\,\E_PH_N+\Ent(P)$. This is the free energy, times $\beta$, of the logarithmic gas without external field. For stable short-range interactions the least free energy at given density is studied by Jex, Lewin and Madsen \cite[Sections~2.1, 2.3 and 2.4]{JLM23}, with universal bounds that are not sharp.

\begin{theorem}\label{thm:T}
Let $N\ge1$, $\beta\ge2$, and let $P$ be a probability density on $\X^N$ with admissible density $\rho$. Then
\begin{equation}\label{eq:T}
\beta\,\E_PH_N+\Ent(P)\ \ge\ \frac\beta2D(\rho)-\Bigl(\frac\beta2-1\Bigr)\Ent(\rho)-\frac\beta2N\log2\pi-\log N! .
\end{equation}
For every $\beta\ge2$ and every $N$ the constant $\frac\beta2N\log2\pi+\log N!$ cannot be replaced by a smaller one. For $\beta=2$, equality holds if and only if $\rho$ is a basic density and $P=C\,|\Delta|^2\prod_ie^{2U^\rho(x_i)}$. For $\beta>2$ and $N\ge2$ equality never holds. For $N=1$ and $\beta>2$ the extremisers are exactly the Cauchy densities on the line or Poisson kernels on the circle, since division by $\beta/2$ gives the one-particle inequality.
\end{theorem}

The \emph{circular $\beta$-ensemble} is the probability density on $\T^N$ proportional to $|\Delta(x)|^\beta$. For $\beta=2\gamma$, Dyson's integral gives
\begin{equation}\label{eq:dyson}
\frac1{(2\pi)^N}\int_{\T^N}|\Delta(x)|^{2\gamma}\dd x=Z_\gamma(N):=\frac{\Gamma(1+\gamma N)}{\Gamma(1+\gamma)^N}\qquad(\gamma\ge0).
\end{equation}
For $0<\beta\le2$, $\gamma=\beta/2$, let
\begin{equation}\label{eq:cN}
c_N(\beta)=\gamma N\log2\pi+\log\frac{\Gamma(1+\gamma N)}{\Gamma(1+\gamma)^N}+(1-\gamma)N\log N .
\end{equation}

\begin{theorem}\label{thm:one}
Let $N\ge1$ and $0<\beta<2$. Let $P$ be a probability density on $\X^N$ with admissible density $\rho$. Then
\begin{equation}\label{eq:Tp}
\beta\,\E_PH_N+\Ent(P)\ \ge\ \frac\beta2D(\rho)+\Bigl(1-\frac\beta2\Bigr)\Ent(\rho)-c_N(\beta).
\end{equation}
Equality holds if and only if $P$ is the image of the circular $\beta$-ensemble under a M\"obius map (for $\X=\T$), or under the inverse Cayley map followed by a map $x\mapsto (\alpha x+\delta)/(\eta x+\zeta)$ of $\R\cup\{\infty\}$ with $\alpha\zeta-\delta\eta>0$ (for $\X=\R$). In particular $\rho$ is then $N$ times one Poisson kernel or Cauchy density.
\end{theorem}

The two formulas agree at $\beta=2$. For $N\ge2$ continuing \eqref{eq:Tp} beyond two fails at every $\beta>2$ (Remark~\ref{rem:false}). For $N=1$ both reduce to \eqref{eq:L} after division by $\beta/2$. The circular ensemble attains \eqref{eq:Tp} for every $0<\beta\le2$, so $c_N(\beta)$ is optimal. Neither theorem requires symmetry or finite entropy of the joint density.

\subsection{Why the equality cases change}
Write $\gamma=\beta/2$. For $0<\gamma\le1$ the proof separates the entropy of the joint law from a normalising integral. We smooth the density by the Poisson kernel and follow this integral until the density becomes uniform. The key identity \eqref{identity} splits analytic degree into two sums of squares. One tests the power sums of the particles, the other tests individual coordinates. Their coefficients are $\gamma$ and $1-\gamma$.

At equality, the first tests recover the power sums of a list of disk parameters. The second force all entries of the list to coincide whenever $1-\gamma>0$. At $\gamma=1$ the second sum disappears. For $\gamma>1$ we combine the bound at two with the static inequality. Equality in the latter would confine the joint law to random level sets, which have zero volume for $N\ge2$.

\proofhead{Guide to the proofs}
After the conformal reduction and determinant estimates of Section~\ref{sec:pre}, Section~\ref{sec:proofL} proves the static inequality and classifies equality. Section~\ref{sec:T} gives a short proof for $\beta\ge2$. The Poisson evolution in Section~\ref{sec:thermal} treats the remaining temperatures and gives a second proof at and above two. Section~\ref{sec:exact} derives the exact static deficit.

\proofhead{Near equality} Theorem \ref{thm:density} gives explicit bounds of order $\sqrt\delta$ at fixed $N$ for a small deficit $\delta$ in \eqref{eq:L}. It controls the density in $L^1$ and the law of the unordered configuration by mean matching distance on the circle, using the Cayley map on the line. For every $N$ and $0<\beta<2$, Theorem~S8 of the supplement controls the relative entropy of the joint law in a centred frame, provided the deficit in \eqref{eq:Tp} is below a positive threshold. For $N\ge2$, Theorem~S9 identifies the supremum $\epsilon_*$ of the possible thresholds, which is not attained. With $\gamma=\beta/2$ it is
\[
 \epsilon_*(N,\beta)=\log\frac{\Gamma(1+\gamma N)}{\Gamma(1+\gamma(N-1))\,\Gamma(1+\gamma)}
   +(1-\gamma)\log\frac{N^N}{(N-1)^{N-1}}-\log N ,
\]
the limiting deficit of the symmetrised law when one particle moves away from the other $N-1$ in the hyperbolic sense and the two groups independently follow M\"obius images of their own circular ensembles. For each $\epsilon<\epsilon_*$, centred laws with deficit at most $\epsilon$ have relative entropy below an explicit bound, and their relative entropy is at most a constant times the deficit. The constant depends on $N$, $\beta$ and $\epsilon$ and is not explicit. Both statements fail for the centred laws with deficit less than $\epsilon_*$. At $\beta=2$ Theorem \ref{thm:joint} controls relative entropy of the full law, for a deficit in \eqref{eq:T} below an explicit threshold. At $\beta>2$ Theorem \ref{thm:sep} characterises all minimising sequences by relative entropy and separation of Cauchy profiles in position or scale.

Section~\ref{sec:cons} applies the bounds to partition functions, exchange energies, random matrix discriminants and optimal transport. The exchange estimate concerns logarithmic repulsion on a line or ring. For basic densities the optimal transport cost and a Kantorovich potential are both explicit.

Numbers prefixed by S refer to the supplement \cite{supp}, \emph{Independent weights and related estimates for the one-dimensional log gas}. The supplement also allows a potential and a probability weight to vary independently. Proposition~S1.1 gives an exponential bound in terms of the Fourier energy of the potential. Conjecture~S1 asks for the smaller finite Toeplitz determinant in its place. Only the proof of the three-particle case of that conjecture uses interval arithmetic.

\section{Preliminaries}\label{sec:pre}

\subsection{The potential on the circle}
On $\T$ write $g(u)=-\log|2\sin\frac u2|$, so $\ell(x,y)=g(x-y)$. We have $g\ge-\log2$ and $g(u)=\sum_{k\ge1}\frac{\cos ku}k$ in $L^2$, so $\hat g(0)=0$ and $\hat g(k)=\frac1{2|k|}$ for $k\ne0$.

\begin{lemma}\label{lem:pot}
Let $\rho$ be an admissible density of mass $N$ on $\T$. Then $U^\rho$ is bounded, $\widehat{U^\rho}(0)=0$, $\widehat{U^\rho}(k)=\frac1{2|k|}\int\rho e^{-ikx}\dd x$ for $k\neq0$, and
\begin{equation}\label{eq:Dfourier}
D(\rho)=\sum_{k\ge1}\frac1k\Bigl|\int_\T\rho e^{-ikx}\dd x\Bigr|^2=\sum_{k\ge1}k\,\bigl|2\widehat{U^\rho}(k)\bigr|^2\in[0,\infty).
\end{equation}
\end{lemma}
\begin{proof}
$U^\rho\ge-N\log2$. For $s\ge0$ and $t\in\R$ we have $st\le s\log s-s+e^t$. With $s=\rho(y)$, $t=\frac12g(x-y)$ this gives $\frac12U^\rho(x)\le\Ent(\rho)-N+\int_\T|2\sin\frac u2|^{-1/2}\dd u<\infty$ for all $x$. The formula for the coefficients is the convolution formula. For $0<r<1$ let $g_r(u)=-\log|1-re^{iu}|=\sum_{k\ge1}\frac{r^k}k\cos ku$. Then $\iint\rho\rho\,g_r=\sum_k\frac{r^k}k|\int\rho e^{-ikx}|^2$. From $|1-e^{iu}|\le|1-re^{iu}|+(1-r)\le2|1-re^{iu}|\le4$ we get $-\log2\le g_r\le g+\log2$, and $g_r\to g$ off $0$. Let $r\to1$, with dominated convergence on the left and monotone convergence on the right.
\end{proof}

\subsection{Conformal transfer}
The Cayley map changes the energy and both entropies by explicit multiples of the same integral. These corrections cancel in each of the two deficits.

\begin{lemma}\label{lem:transfer}
Let $\varphi(x)=2\arctan x$, $\R\to\T$, and $J(x)=\varphi'(x)=\frac2{1+x^2}$. Let $P$ be a law on $\R^N$ with admissible density $\rho$, let $\tilde P$ be its image under $\varphi$ in each variable, and $\tilde\rho$ the density of $\tilde P$. Then $\tilde\rho$ is admissible, all quantities below are well defined, and with $A_J=\int_\R\rho\log J\dd x\in\R$
\[ \E_PH_N=\E_{\tilde P}H_N+\tfrac{N-1}2A_J,\ \ D(\rho)=D(\tilde\rho)+NA_J,\ \ \Ent(\rho)=\Ent(\tilde\rho)+A_J,\ \ \Ent(P)=\Ent(\tilde P)+A_J,\]
the last one if $P$ is a probability density. The same formulas hold if $\varphi:\T\to\T$ is a M\"obius map and $J=\varphi'$. In particular the two quantities
\begin{equation}\label{eq:inv}
\E_PH_N-\tfrac12D(\rho)+\tfrac12\Ent(\rho),\qquad \beta\,\E_PH_N+\Ent(P)-\tfrac\beta2D(\rho)-\bigl(1-\tfrac\beta2\bigr)\Ent(\rho)
\end{equation}
do not change under these maps.
\end{lemma}
\begin{proof}
For $\theta=\varphi(x)$, $\theta'=\varphi(y)$ we have $e^{i\theta}=\frac{1+ix}{1-ix}$, hence $|e^{i\theta}-e^{i\theta'}|=\frac{2|x-y|}{\sqrt{(1+x^2)(1+y^2)}}$ and
\begin{equation}\label{eq:conf}
-\log|x-y|=-\log|e^{i\theta}-e^{i\theta'}|+\tfrac12\log J(x)+\tfrac12\log J(y).
\end{equation}
The same holds for M\"obius maps of $\T$. As $|\log J|\le\log2+2\log(1+|x|)$, $A_J$ is finite. Since $\tilde\rho(\varphi(x))J(x)=\rho(x)$, $\int\tilde\rho\log_+\tilde\rho\le\int\rho(\log_+\rho+|\log J|)<\infty$, and the formula for $\Ent(\rho)$ follows; it also shows that $\Ent(\rho)$ is finite, because $\Ent(\tilde\rho)$ is bounded below. The formula for $\Ent(P)$ is the same computation. By \eqref{eq:conf} and $g\ge-\log2$ the negative part of $-\log|x_i-x_j|$ is $P$-integrable. Sum \eqref{eq:conf} over the pairs: each point occurs in $N-1$ pairs. Integrate \eqref{eq:conf} against $\rho\otimes\rho$ for the formula for $D$. In the first expression in \eqref{eq:inv} the coefficient of $A_J$ is $\frac{N-1}2-\frac N2+\frac12=0$, in the second it is $\beta\frac{N-1}2+1-\frac{\beta N}2-1+\frac\beta2=0$.
\end{proof}

The Cayley map extends to the conformal map $z\mapsto\frac{1+iz}{1-iz}$ of $\HH$ onto $\Disc$. It maps harmonic measures to harmonic measures, so it carries $c_z\dd x$ to $p_a\dd x$ with $a=\frac{1+iz}{1-iz}$, basic densities to basic densities, and the functions $B$ to each other up to a constant of modulus one. It preserves the cyclic order, so it carries comonotone configurations to comonotone configurations up to relabelling. Therefore Theorem \ref{thm:L}(a),(b) and Theorems \ref{thm:T} and~\ref{thm:one} on $\R$ follow from the case of $\T$. (The converse of the transfer, needed for the sharpness of constants, is used only for densities that are bounded by a multiple of a Cauchy density or have compact support.)

\subsection{Szeg\H o's inequality at finite \texorpdfstring{$N$}{N}}
For an integrable weight $w\ge0$ on $\T$, not almost everywhere $0$, let $D_n(w)=\det(\hat w(j-k))_{0\le j,k<n}$, the Gram determinant of $1,z,\dots,z^{n-1}$ $(z=e^{ix})$ in $L^2(w\frac{\mathrm dx}{2\pi})$; $D_0=1$. By the Heine--Szeg\H o identity (expand the determinants)
\begin{equation}\label{eq:heine}
\int_{\T^N}|\Delta(x)|^2\prod_iw(x_i)\dd x=N!\,(2\pi)^ND_N(w).
\end{equation}

\begin{lemma}\label{lem:szego}
Let $\phi$ be a bounded real function on $\T$ with $S(\phi)=\sum_{k\ge1}k|\hat\phi(k)|^2<\infty$. Then for every $N\ge1$
\begin{equation}\label{eq:szego}
D_N(e^\phi)\le\exp\bigl(N\hat\phi(0)+S(\phi)\bigr).
\end{equation}
Equality holds if and only if $e^\phi=c/|Q(e^{ix})|^2$ with $c>0$ and a polynomial $Q$ of degree at most $N$ with $Q(0)=1$ and without zeros in $\{|z|\le1\}$. If $a_1,\dots,a_N\in\Disc$, $Q(z)=\prod_j(1-\overline{a_j}z)$, then
\begin{equation}\label{eq:cauchydet}
D_N(1/|Q|^2)=\prod_{j,l=1}^N\frac1{1-\overline{a_j}a_l}.
\end{equation}
\end{lemma}
For $G=e^{\hat\phi(0)}$ the ratio $D_n(e^\phi)/G^n$ is non-decreasing, as shown below. See also \cite[Rem.~3.2]{DIK13}. Szeg\H o originally assumed a strictly positive weight with a H\"older continuous derivative \cite[p.~693]{Ibr68}, \cite[p.~3]{Sim04}. Under the hypotheses here, the limit $e^{S(\phi)}$ follows from Ibragimov \cite[Thm.~1, (2), pp.~693--694]{Ibr68}. Simon gives it in our Fourier convention \cite[Thm.~1.1, (1.5)]{Sim04}. The same limit follows directly from \cite[Thm.~6.2.15, (6.2.60), p.~342]{Sim05}. To use the book's probability normalisation, divide $e^\phi$ by its mean $M$. This multiplies both the size-$N$ determinant and $G^N$ by $M^{-N}$ and leaves $S(\phi)$ unchanged. In all three sources the index $m$ denotes a determinant of size $m+1$. For the finite bound, take $m=N-1$ and centre $\phi$ by subtracting $\hat\phi(0)$ in the proof of \cite[Thm.~8.1, pp.~21--22]{Sim04}. We include the argument to identify all equality cases.
\begin{proof}
\emph{(i)} Let $w=e^\phi$, $G=e^{\hat\phi(0)}$. As $D_n(w)$ is also the Gram determinant of $z,\dots,z^n$, the ratio $D_{n+1}/D_n$ is the squared distance of $1$ from the span of $z,\dots,z^n$, i.e.\ the minimum of $\int|q|^2w\frac{\mathrm dx}{2\pi}$ over polynomials $q$ of degree $\le n$ with $q(0)=1$. By Jensen's inequality, and since $\int\log|q|\frac{\mathrm dx}{2\pi}\ge\log|q(0)|=0$,
\[ \int|q|^2w\,\tfrac{\mathrm dx}{2\pi}\ge\exp\Bigl(\int(2\log|q|+\phi)\tfrac{\mathrm dx}{2\pi}\Bigr)\ge G .\]
So $D_{n+1}\ge G\,D_n$ and $n\mapsto D_n/G^n$ is non-decreasing. If $D_{n+1}=G\,D_n$, then for the minimiser $q$ the function $|q|^2w$ is constant, equal to $G$, and $q$ has no zeros in $\Disc$; it has none on $\T$ since $w$ is bounded.

\emph{(ii)} Let $Q=\prod_{j=1}^n(1-\overline{a_j}z)$. We show $D_n(1/|Q|^2)=\prod_{j,l}(1-\overline{a_j}a_l)^{-1}$. By continuity we may assume that the $a_j$ are distinct and not $0$. $D_n(1/|Q|^2)$ is the Gram determinant of $z^k/Q$, $0\le k<n$, in $L^2(\frac{\mathrm dx}{2\pi})$. The functions $k_j=(1-\overline{a_j}z)^{-1}$ are combinations of these: $k_j=\sum_kC_{jk}z^k/Q$ with $\sum_kC_{jk}z^k=Q_j(z):=\prod_{l\ne j}(1-\overline{a_l}z)$. Since $\langle h,k_l\rangle=h(a_l)$ for $h$ in the Hardy space, the Gram matrix of the $k_j$ is $(1-\overline{a_j}a_l)^{-1}$, with determinant $\prod_{j<l}|a_j-a_l|^2\prod_{j,l}(1-\overline{a_j}a_l)^{-1}$ by Cauchy's formula. With $t_m=1/\overline{a_m}$ the matrix $(Q_j(t_m))_{j,m}=C\,(t_m^k)_{k,m}$ is diagonal, and
\[ \det C=\frac{\prod_jQ_j(t_j)}{\prod_{j<l}(t_l-t_j)}
=\frac{\prod_j\overline{a_j}^{\,-(n-1)}\prod_{j\ne l}(\overline{a_j}-\overline{a_l})}{\prod_j\overline{a_j}^{\,-(n-1)}\prod_{j<l}(\overline{a_j}-\overline{a_l})},\qquad |\det C|=\prod_{j<l}|a_j-a_l| .\]
Division by $|\det C|^2$ gives the claim. For $\phi=-\log|Q|^2$ we have $\hat\phi(0)=0$ and $\hat\phi(k)=\frac1k\sum_j\overline{a_j}^k$ for $k\ge1$, so $S(\phi)=\sum_{j,l}\sum_k\frac1k(\overline{a_j}a_l)^k=-\sum_{j,l}\log(1-\overline{a_j}a_l)=\log D_n(e^\phi)$. So there is equality in \eqref{eq:szego} for $N=n$, and also for $N>n$ (add zeros $a_j=0$). A constant factor $c$ changes both sides of \eqref{eq:szego} by $c^N$. This proves \eqref{eq:cauchydet} and the ``if'' part.

\emph{(iii)} Let first $\phi$ be real analytic. The Fourier partial sums $T_M$ of $e^{-\phi}$ converge to $e^{-\phi}$ uniformly with their derivatives, so $T_M>0$ for large $M$. By the Fej\'er--Riesz theorem $T_M=|Q_M|^2/c_M$ with a polynomial $Q_M$ of degree $\le M$ without zeros in $\{|z|\le1\}$, $Q_M(0)=1$. Let $w_M=1/T_M$ and $\phi_M=\log w_M$; then $\hat\phi_M(0)=\log c_M$. By (i) and (ii), for $M\ge N$,
\[ D_N(w_M)e^{-N\hat\phi_M(0)}\le D_M(w_M)e^{-M\hat\phi_M(0)}=e^{S(\phi_M)} .\]
Let $M\to\infty$; since $\phi_M\to\phi$ in $C^1$, \eqref{eq:szego} follows. For general $\phi$ apply this to the Poisson integrals $\phi_r$, $\hat\phi_r(k)=r^{|k|}\hat\phi(k)$. They are bounded by $\|\phi\|_\infty$ and converge to $\phi$ almost everywhere as $r\to1$, so $D_N(e^{\phi_r})\to D_N(e^\phi)$, while $S(\phi_r)\le S(\phi)$.

\emph{(iv) Equality.} If $D_N(e^\phi)=G^Ne^{S(\phi)}$, then \eqref{eq:szego} for $N+1$ gives $D_{N+1}\le G\,D_N$. So there is equality in (i) for $n=N$, and $e^\phi=G/|q|^2$ with $q$ as claimed.
\end{proof}

\begin{corollary}\label{cor:S}
For every admissible density $\rho$ of mass $N$ on $\T$, $D_N(e^{2U^\rho})\le e^{D(\rho)}$, with equality if and only if $\rho$ is a basic density.
\end{corollary}
\begin{proof}
By Lemma \ref{lem:pot}, $\phi=2U^\rho$ is bounded, $\hat\phi(0)=0$ and $S(\phi)=D(\rho)$. In the case of equality $e^{2U^\rho}=c/|Q|^2$, and $\hat\phi(0)=0$ gives $c=1$. So $U^\rho=-\sum_{j=1}^N\log|1-\overline{a_j}e^{ix}|$, where some $a_j$ may be $0$. By $\int p_ae^{-ikx}\dd x=\overline a^k$ for $k\ge0$ and Lemma \ref{lem:pot},
\begin{equation}\label{eq:Upa}
U^{p_a}(x)=\re\sum_{k\ge1}\frac{\overline a^ke^{ikx}}k=-\log|1-\overline ae^{ix}| .
\end{equation}
So $\rho$ and $\sum_jp_{a_j}$ have the same mass and the same potential, hence the same Fourier coefficients. The converse is the same computation backwards.
\end{proof}

\subsection{Reproducing kernels}
Let $w$ be bounded above and below by positive constants, and let $K_w$ be the reproducing kernel of the polynomials of degree $<N$ in $L^2(w\frac{\mathrm dx}{2\pi})$. If $T=(\int z^j\overline{z^k}w\frac{\mathrm dx}{2\pi})_{j,k<N}$ and $m(x)=(1,e^{ix},\dots,e^{i(N-1)x})$, then $K_w(x,y)=m(x)(T^{t})^{-1}m(y)^*$. Hence $(K_w(x_i,x_j))_{i,j}=M(T^t)^{-1}M^*$ with the Vandermonde matrix $M$, and
\begin{equation}\label{eq:had}
|\Delta(x)|^2=D_N(w)\det\bigl(K_w(x_i,x_j)\bigr)_{i,j}\le D_N(w)\prod_{i=1}^NK_w(x_i,x_i)
\end{equation}
by Hadamard's inequality for positive semidefinite matrices. If $\Delta(x)\neq0$, there is equality if and only if $K_w(x_i,x_j)=0$ for all $i\ne j$. The function
\[ \rho_w=\tfrac1{2\pi}K_w(x,x)w(x),\qquad\textstyle\int_\T\rho_w=N, \]
is the density of the determinantal law with density proportional to $|\Delta|^2\prod w(x_i)$. The function $x\mapsto K_w(x,x)$ is continuous and positive.

\begin{lemma}\label{lem:model}
Let $\rho=\sum_{j=1}^Np_{a_j}$ with associated function $B$, $Q(z)=\prod_j(1-\overline{a_j}z)$ and $w=1/|Q|^2=e^{2U^\rho}$. Then
\begin{equation}\label{eq:model}
K_w(x,y)=Q(e^{ix})\overline{Q(e^{iy})}\ \frac{1-B(x)\overline{B(y)}}{1-e^{i(x-y)}}\quad(x\ne y),\qquad \rho_w=\rho .
\end{equation}
\end{lemma}
\begin{proof}
Let $P(z)=\prod_j(z-a_j)$ and write $B(z)=P(z)/Q(z)$ also for $|z|\le1$. For $|y|<1$ put $k_y(z)=\frac{1-\overline{B(y)}B(z)}{1-\overline yz}$. The function $Q(z)\overline{Q(y)}-P(z)\overline{P(y)}$ vanishes at $z=1/\overline y$, because $Q(1/\overline y)=\overline y^{-N}\overline{P(y)}$ and $P(1/\overline y)=\overline y^{-N}\overline{Q(y)}$. So $k_y=q_y/Q$ with a polynomial $q_y$ of degree $<N$. Let $h=q/Q$ with $\deg q<N$. On $|z|=1$ we have $h\overline B=q/P$, which has only negative frequencies, so $h\overline B$ is orthogonal to $(1-\overline yz)^{-1}$ in $L^2(\frac{\mathrm dx}{2\pi})$ and $\langle h,k_y\rangle=h(y)$. Thus $k_y$ is the reproducing kernel of $\{q/Q\}$ in $L^2(\frac{\mathrm dx}{2\pi})$, and $K_w(z,y)=Q(z)\overline{Q(y)}k_y(z)$. Let $|y|\to1$, and then $x\to y$: the limit of the quotient in \eqref{eq:model} is $\frac{\mathrm d}{\mathrm dx}\arg B=2\pi\rho(x)$.
\end{proof}

\section{The sharp inequality and its equality cases}\label{sec:proofL}

For each weight, Hadamard's inequality gives a bound in terms of a Toeplitz determinant and the diagonal of a reproducing kernel. With $w=e^{2U^\rho}$, Szeg\H o's inequality bounds the logarithm of that determinant by $D(\rho)$. The diagonal then enters only through a comparison of two densities of mass $N$.

\begin{proof}[Proof of Theorem \ref{thm:L}\textup{(a),(b)}]
By Lemma~\ref{lem:transfer} it suffices to work on $\T$. The case $\E_PH_N=\infty$ is immediate and excludes equality. Assume $\E_PH_N<\infty$. Then the $x_i$ are $P$-almost surely distinct. Put $\phi=2U^\rho$ and $w=e^\phi$, a bounded weight, bounded below by a positive constant.

\emph{Hadamard.} Take logarithms in \eqref{eq:had} and then the expectation:
\[ -2\,\E_PH_N\le\log D_N(w)+\int\rho(x)\log K_w(x,x)\dd x=\log D_N(w)+\int\rho\log(2\pi\rho_w)-\int\rho\phi .\]
\emph{Gibbs.} Since $\int\rho_w=\int\rho=N$, $\int\rho\log\rho_w\le\int\rho\log\rho$, with equality if and only if $\rho_w=\rho$.

\emph{Szeg\H o.} By Corollary \ref{cor:S}, $\log D_N(w)\le D(\rho)$. As $\int\rho\phi=2D(\rho)$, we get
\[ -2\,\E_PH_N\le D(\rho)+\int\rho\log(2\pi\rho)-2D(\rho), \]
which is \eqref{eq:L}.

\emph{Equality.} If equality holds, then $\rho$ is a basic density by Corollary \ref{cor:S}. For basic $\rho$ Lemma \ref{lem:model} gives $\rho_w=\rho$, so for basic $\rho$ equality in \eqref{eq:L} is equivalent to $K_w(x_i,x_j)=0$ for $i\ne j$, $P$-almost surely. By \eqref{eq:model} this says that the points are distinct and $B(x_1)=\dots=B(x_N)$. As $B:\T\to\T$ is a covering of degree $N$, the set $\{x_i\}$ is then the full solution set of $B=\lambda$ for a random $\lambda$. Let $\tau$ be the law of $\lambda$. For continuous $h$ on the unit circle
\[ N\int h\dd\tau=\E_P\sum_ih(B(x_i))=\int_\T h(B(x))\,\rho(x)\dd x=\frac1{2\pi}\int_\T h(B(x))\,|B'(x)|\dd x=N\int h\,\frac{\mathrm d\theta}{2\pi},\]
so $\tau$ is uniform. Conversely, for uniform $\lambda$ the expected number of points of $\{B=\lambda\}$ in a set $A$ is $\frac1{2\pi}\int_A|B'|=\int_A\rho$. For $N\ge2$, consecutive solutions enclose one unit of mass, so their angular gaps are at least $1/\|\rho\|_\infty$. Thus the interaction energy is finite. The law of the solution set (with any numbering of the points) has density $\rho$, and there is equality.
\end{proof}

\begin{remark}\label{rem:Lplus}
The first two steps hold for every bounded real $\phi$. For every law $P$ with density $\rho$ on $\T$ they give
\[ \E_PH_N\ge\frac12\Bigl[\int\rho\phi-\log D_N(e^\phi)\Bigr]-\frac12\int\rho\log(2\pi\rho).\]
Inequality \eqref{eq:L} is the choice $\phi=2U^\rho$ followed by Szeg\H o's inequality.
\end{remark}

\begin{remark}\label{rem:spike}
One cannot minimise the right side of \eqref{eq:L}, plus $\int V\rho$, over $\rho$ to bound ground state energies in an external potential $V$. A part of $\rho$ of mass $m\in(0,1)$ concentrated on an interval of length $\eps$ contributes about $-\frac12m(1-m)\log\frac1\eps\to-\infty$. The pointwise form in Theorem \ref{thm:disc} does not have this defect.
\end{remark}

\section{Free energy for \texorpdfstring{$\beta\ge2$}{beta at least 2}}\label{sec:T}

At $\beta=2$ the same Toeplitz determinant normalises a probability law on configurations. This gives a short proof at the transition. To pass above it we add a positive multiple of the static inequality.

\begin{proof}[Proof of Theorem \ref{thm:T}]
Let $\X=\T$ (Lemma \ref{lem:transfer}). Both terms on the left of \eqref{eq:T} are bounded below, so we may assume that they are finite.

\emph{$\beta=2$.} Let $W=|\Delta|^2\prod_ie^{2U^\rho(x_i)}$. By \eqref{eq:heine} and Corollary \ref{cor:S}, $\int W\le N!\,(2\pi)^Ne^{D(\rho)}$. By Jensen's inequality $\int P\log(P/W)\ge-\log\int W$. As $\int P\log W=-2\E_PH_N+2D(\rho)$,
\[ 2\,\E_PH_N+\Ent(P)\ge2D(\rho)-D(\rho)-N\log2\pi-\log N!,\]
which is \eqref{eq:T}. Equality holds if and only if $\rho$ is basic and $P=W/\int W$. For basic $\rho$ the density of $W/\int W$ is $\rho_w$ with $w=e^{2U^\rho}$, and $\rho_w=\rho$ by Lemma \ref{lem:model}. So this law $P$ does have density $\rho$.

\emph{$\beta>2$.} Add $(\beta-2)$ times \eqref{eq:L}. If $N\ge2$, equality would require equality in \eqref{eq:L}. By Theorem \ref{thm:L}(b) $P$ would then be carried by the configurations that are level sets of one function $B$. They form a Lebesgue null set in $\T^N$. This is impossible for a probability density.

\emph{The constant.} By Lemma \ref{lem:transfer} we may work on $\R$. Let $c(x)=\frac1{\pi(1+x^2)}$, $c_j(x)=c(x-jR)$, $\rho_R=\sum_{j=1}^Nc_j$, and let $P_R=\frac1{N!}\sum_\sigma P_\sigma$, $P_\sigma=\prod_ic_{\sigma(i)}(x_i)$, be the symmetrised product. Then $\E H_N=\sum_{i<j}\iint c_ic_j\ell$, so $\frac12D(\rho_R)-\E H_N=\frac N2D(c)$. By $\log(1+\sum_ku_k)\le\sum_k\sqrt{u_k}$,
\begin{align*}
\Ent(P_R)&=\frac1{N!}\sum_\sigma\int P_\sigma\log P_R\le-\log N!+N\Ent(c)+\sum_{\tau\ne \mathrm{id}}\int\sqrt{P_{\mathrm{id}}P_\tau}\,,\\
\Ent(\rho_R)&\le N\Ent(c)+\sum_{j\ne k}\int\sqrt{c_jc_k}\,.
\end{align*}
The error terms tend to $0$ as $R\to\infty$. So the difference of the two sides of \eqref{eq:T} is at most
\[ -\log N!+\tfrac\beta2N\,\Ent(c)-\tfrac\beta2N\,D(c)+\tfrac\beta2N\log2\pi+\log N!+o(1)=o(1),\]
because $\Ent(c)-D(c)=-\log2\pi$ (equality in \eqref{eq:L} for $N=1$).
\end{proof}

\begin{remark}\label{rem:false}
Extend the formula \eqref{eq:cN} to $\beta>2$ for this comparison. Let $N\ge2$ and $h(\gamma)=\log Z_\gamma(N)+(1-\gamma)N\log N-\log N!$, so that $c_N(\beta)=\frac\beta2N\log2\pi+\log N!+h(\beta/2)$. By \eqref{eq:dyson}, $h$ is convex, $h(1)=0$, and by Stirling's formula $h(\gamma)=N\log N-\log N!+\frac12\log N-\frac{N-1}2\log(2\pi\gamma)+o(1)\to-\infty$ as $\gamma\to\infty$. A convex function that tends to $-\infty$ at $+\infty$ is strictly decreasing. So $h<0$ on $(1,\infty)$ and $h>0$ on $[0,1)$. By Theorem \ref{thm:T}, inequality \eqref{eq:Tp} is therefore false for every $\beta>2$ and $N\ge2$.
\end{remark}

\begin{remark}
As in Remark \ref{rem:spike}, \eqref{eq:T} gives no bound for partition functions with $\beta>2$ by minimisation over $\rho$. On $\T$ one has instead, from $|\Delta|^\beta=|\Delta|^{\beta-2}|\Delta|^2$, \eqref{eq:had} and \eqref{eq:heine}, for every bounded weight $w$ with bounded inverse
\[ \int_{\T^N}|\Delta|^\beta\prod_ie^{-\beta V(x_i)}\dd x\le N!\,(2\pi)^N\,D_N(w)^{\beta/2-1}\,D_N\bigl(\kappa_w^{\beta/2-1}e^{-\beta V}\bigr),\qquad \kappa_w(x)=K_w(x,x).\]
\end{remark}

\section{A Poisson evolution for the free energy}\label{sec:thermal}

We now prove Theorem~\ref{thm:one} and give a second proof of Theorem~\ref{thm:T}. The difficulty below two is that the normalising integral contains a fractional power of the density as well as its potential. We smooth both together. The degree identity in Lemma~\ref{shift} gives the sign of the derivative in \eqref{rate}, and equality in the resulting variational estimate determines the parameters.

We use $z=e^{ix}$ to identify angles and unit complex numbers. In this section $\Delta(z)=\prod_{i<j}(z_j-z_i)$ and $\dd\omega=\dd x/(2\pi)$. Our Fourier parameter $a$ is conjugate to the disk centre in Section~\ref{sec:not}, so
\[
 K_a(z)=\frac{1-|a|^2}{|1-az|^2}=2\pi p_{\bar a}(x),\qquad
 \int z^{-k}K_a(z)\dd\omega(z)=a^k\quad(k\ge1).
\]
For $0<q\le1$ set
\begin{equation}\label{W}
 W_q^\rho(z)=|\Delta(z)|^{2q}\prod_{i=1}^N
   e^{2qU^\rho(z_i)}\left(\frac{\rho(z_i)}N\right)^{1-q},
 \qquad A_q^\rho=\int W_q^\rho\dd x^N.
\end{equation}
Use $0^0=1$. Write $q=\min(\gamma,1)$, $\gamma=\beta/2$. Equality is impossible if $\gamma>1$ and $N\ge2$. In the other cases we will show that equality is equivalent to the existence of $a_j\in\Disc$ such that
\begin{equation}\label{eqmodel}
 \rho(z)=\frac1{2\pi}\sum_j K_{a_j}(z),\qquad
 P(z)=W_q^\rho(z)/A_q^\rho,\qquad q<1\ \Longrightarrow\ a_1=\cdots=a_N.
\end{equation}
All equalities of densities hold almost everywhere. Define the deficit as the left side minus the right side in \eqref{eq:Tp} for $\gamma\le1$ and \eqref{eq:T} for $\gamma>1$.

\subsection{Normalisation and the entropy reduction}
Fix $0<\gamma\le1$ and let $\delta=1-\gamma$. Write
\[
 Z_\gamma=\frac{\Gamma(1+\gamma N)}{\Gamma(1+\gamma)^N},\qquad
 \dd L_\gamma=Z_\gamma^{-1}|\Delta|^{2\gamma}\dd\omega^N .
\]
Dyson's integral makes $L_\gamma$ a probability measure \cite[(1.10) and (1.12)]{FW08}. We include the argument used to verify the real exponent since all constants depend on this normalisation.

Dyson \cite[(104), (133), pp.~149, 151]{Dys62} conjectured the normalising integral \eqref{eq:dyson} and used Carlson's theorem to reduce positive real powers to even integer powers. Wilson \cite[theorem, (1)--(4), p.~1040]{Wil62} proved the general constant-term identity for nonnegative integer exponents. Taking all exponents equal gives the required integer case. In his note added in proof, Dyson \cite[p.~152]{Dys62} credits Wilson and Gunson with independent proofs.

\proofhead{From integer moments to real exponents}
For integers $m_i\ge0$ take the constant term of $\prod_i\prod_{j\ne i}(1-z_i/z_j)^{m_i}$. If all exponents are positive, interpolation at zero gives
\[
 \sum_i\prod_{j\ne i}(1-z_i/z_j)^{-1}=1 .
\]
The constant term is therefore the sum over lowering one $m_i$ by one. If $m_i=0$, taking the constant term in $z_i$ deletes that variable. These are Good's recurrence and boundary data \cite[p.~1884]{Good70}, with solution $(\sum m_i)!/\prod m_i!$. Taking $m_i=m$ gives the integer moments of $X=|\Delta|^2$ under $\omega^N$.

For $1\le i<N$, take the product of measures $(1-u_i)^{i-1}\dd u_i$ on $(0,1)$, independent of $X$. The factor $\prod_i u_i(1-u_i)^i$ has moment of order $s\ge0$ equal to
\[
 \prod_{i=1}^{N-1}\frac{\Gamma(s+1)\Gamma(i(s+1))}{\Gamma((i+1)(s+1))}
 =\frac{\Gamma(s+1)^N}{\Gamma(N(s+1))}.
\]
Multiply $X$ by this factor. Its integer moments now agree with those of $\prod_{i=1}^{N-1}v_i^N$ under $\prod_i v_i^{i-1}\dd v_i$, namely $\Gamma(Ns+1)/\Gamma(Ns+N)$. Both products have bounded support. Polynomial approximation gives the identity for every real $s\ge0$. Cancel the positive factor and take $s=\gamma$.

\proofhead{The exact deficit}
Abbreviate $A=A_\gamma^\rho$, $W=W_\gamma^\rho$ and $B_\gamma=\gamma N\log(2\pi)+\log Z_\gamma$. Assume for now that $\E_P H_N$ and $\Ent(P)$ are finite. Expanding $\log W$ gives the left side of \eqref{eq:Tp} minus its right side as
\begin{equation}\label{kl}
 \KL(P\,\|\,W/A)+B_\gamma+\gamma D(\rho)-\log A.
\end{equation}
Here $\KL(P\,\|\,Q)=\int P\log(P/Q)$ on the support of $P$. In the expansion,
\[
 \E_P\log W=-2\gamma\E_P H_N+2\gamma D(\rho)+\delta(\Ent(\rho)-N\log N).
\]
Indeed $\E_P\sum_i U^\rho(z_i)=D(\rho)$ and $\E_P\sum_i\log(\rho(z_i)/N)=\Ent(\rho)-N\log N$. Zero sets of $\rho$ carry no coordinate mass, and collisions have measure zero. The bounds in Section~\ref{end} imply $0<A<\infty$. Relative entropy is nonnegative with equality precisely at $P=W/A$. It remains to bound $\log A$ and to retain its equality information.

\subsection{An identity for analytic degree}
\label{sec:degree}
Work in the closure $\mathcal H_\gamma$ of \emph{all} analytic polynomials in $L^2(L_\gamma)$, with inner product linear in its second variable. Let $M_i$ be multiplication by $z_i$, $S_k=\sum_i M_i^k$ and $E=\sum_i z_i\partial_{z_i}$. The norm is definite since the density is positive off the diagonals. The $M_i$ are isometries. Simultaneous rotation makes distinct homogeneous degrees orthogonal. Thus each $M_i^*$ lowers degree by one and vanishes on constants.

\begin{lemma}\label{shift}
For $0<\gamma\le1$ and every symmetric analytic polynomial $G$,
\begin{equation}\label{identity}
 \langle G,EG\rangle
 =\gamma\sum_{k\ge1}\|S_k^*G\|^2+
 \delta\sum_{i=1}^N\sum_{k\ge1}\|(M_i^*)^kG\|^2 .
\end{equation}
\end{lemma}
\begin{proof}
Let $s_{ij}$ swap coordinates. On each finite-dimensional homogeneous space use the type A Dunkl operator multiplied by $z_i$ \cite[Def.~2.5]{Dunkl}, \cite[(3.1)--(3.4)]{LV},
\[
 X_i=z_i\partial_{z_i}+\gamma\sum_{j\ne i}
             \frac{z_i}{z_i-z_j}(I-s_{ij}).
\]
The differences are divisible by $z_i-z_j$, so $X_i$ preserves degree and its range is in $M_i\mathcal H_\gamma$.
To check symmetry on a block, smooth the weight to $\prod_{l<m}(|z_l-z_m|^2+\varepsilon)^\gamma$. For a pair put $d=|z_i-z_j|$, $a=z_i/(z_i-z_j)$. Integration by parts for $-i\partial_{x_i}$ adds to its adjoint the multiplier
\[
 \gamma\,\frac{d^2}{d^2+\varepsilon}\,(a-\bar a).
\]
The formal adjoint of $a(I-s_{ij})$ is $\bar a-a s_{ij}$. With the same symmetric cutoff $d^2/(d^2+\varepsilon)$ on this difference operator the terms cancel exactly. The cutoff is at most one, and the divided differences are polynomials. Dominated convergence on polynomial pairs proves symmetry for the original weight.

Hence $X_i$ annihilates $\ker M_i^*$ on each block. Direct subtraction gives \cite[Lemma~4.6(ii), (4.20b) with $J=\{i\}$]{LV}
\[
 [X_i,M_i]=M_i\Big(I+\gamma\sum_{j\ne i}s_{ij}\Big).
\]
Apply this to $M_i^*G$ and use $X_i=X_iM_iM_i^*$ to obtain
\[
 X_i=M_iX_iM_i^*+M_i\Big(I+\gamma\sum_{j\ne i}s_{ij}\Big)M_i^* .
\]
Iteration ends at degree zero. For symmetric $G$, $X_iG=z_i\partial_{z_i}G$. Write $u_i=(M_i^*)^kG$. Since $s_{ij}u_i=u_j$, at step $k$ the sum of the forms over $i$ is
\[
 \sum_i\|u_i\|^2+\gamma\sum_{i\ne j}\langle u_i,u_j\rangle
 =\gamma\Big\|\sum_i u_i\Big\|^2+\delta\sum_i\|u_i\|^2 .
\]
This proves \eqref{identity} on each block. Sum over the finitely many degrees, using orthogonality after shifting by a fixed $k$.
\end{proof}

The restriction $\gamma\le1$ ensures that the second sum has nonnegative coefficient in the variational argument below. For comparison, in the algebra of symmetric functions with Jack parameter $\alpha$, Nazarov and Sklyanin \cite[p.~2 after (1.3), p.~6 (5.1)--(5.2)]{NS13} write the weight operator as $\sum_{k\ge1}p_kp_k^*$, with $p_k^*=\alpha k\,\partial_{p_k}$. At $\alpha=1/\gamma$ its quadratic form, multiplied by $\gamma$, has the form of the first sum in \eqref{identity}. Here the adjoints are taken in the finite circular ensemble, and \eqref{identity} also measures the individual coordinate shifts.

\subsection{A variational form and the Poisson evolution}
Let $G$ be a uniform limit of symmetric analytic polynomials whose Euler derivatives also converge uniformly, to $EG$. Analytic tests below are uniform limits on $\T^N$ of analytic polynomials. Put $\dd\mu=|G|^2\dd L_\gamma$ and define
\[
 \mathcal V(A,u)=\int (2\re(Au)-|u|^2)\dd\mu,\qquad
 S_k(z)=\sum_i z_i^k .
\]
For every $m$ and arbitrary analytic tests $u_k,v_{ik}$, Lemma~\ref{shift} gives
\begin{equation}\label{var}
 \sum_{k=1}^m\left[\gamma\mathcal V(S_k,u_k)+
       \delta\sum_i\mathcal V(z_i^k,v_{ik})\right]\le\re\langle G,EG\rangle .
\end{equation}
For polynomials apply $\|y\|^2\ge 2\re\langle y,h\rangle-\|h\|^2$ with $h=Gu_k$ or $Gv_{ik}$ to each retained square. Discarding the other terms uses $\delta\ge0$. Pass to the uniform limits with $m$ fixed. This order avoids applying an unbounded operator to an unspecified vector.

\proofhead{The smoothed input}
For $k\ge1$, $s>0$, set $r=e^{-s}$ and
\[
 m_k=\int z^{-k}\rho(z)\dd x,\qquad w_k=r^k m_k,\qquad
 \Phi_s=\sum_{k\ge1}\frac{|w_k|^2}{k}.
\]
Define
\[
 V_s(z)=\re\sum_{k\ge1}\frac{w_k z^k}k,\qquad
 p_s(z)=1+\frac2N\re\sum_{k\ge1}w_k z^k .
\]
These are the regularised potential and the Poisson average of $2\pi\rho/N$. In particular $p_s>0$ and $\int p_s\dd\omega=1$. All series and their derivatives converge uniformly for $s$ bounded away from zero since $|m_k|\le N$. Consider
\begin{equation}\label{gap}
 L(s)=\log I_s-\gamma\Phi_s,\quad
 I_s=\int\prod_i e^{2\gamma V_s(z_i)}p_s(z_i)^\delta\dd L_\gamma .
\end{equation}
With $\mu$ the measure in $I_s$ including its weight, differentiation gives
\begin{equation}\label{rate}
 L'(s)=\frac1{I_s}\int R_s\dd\mu+2\gamma\sum_{k\ge1}|w_k|^2,\qquad
 R_s=\sum_i\left(2\gamma\dot V_s+\delta\frac{\dot p_s}{p_s}\right)(z_i).
\end{equation}
The dot is $\partial_s$. On compact positive time intervals $p_s$ has a uniform positive minimum. This justifies the derivative of the fractional power. We have $L(+\infty)=0$ by uniform convergence. The next step proves $L'\ge0$.

\subsection{The test functions that give monotonicity}
Fix a positive time and suppress $s$. For $\widehat h(j)=\int z^{-j}h\dd\omega$ let
\[
 g(z)=\tfrac12\widehat{\log p}(0)+\sum_{j\ge1}\widehat{\log p}(j)z^j,
 \qquad b(z)=e^{g(z)}=\sum_{j\ge0}b_jz^j .
\]
Then $|b|^2=p$ on $\T$. Positivity and smoothness give absolutely summable Fourier coefficients with a finite first absolute moment for $g$, hence for $b$ and $1/b$ by the exponential series. In \eqref{var} take
\[
 G(z)=\exp\sum_i\left(\gamma\sum_{k\ge1}w_kz_i^k/k+\delta g(z_i)\right).
\]
It produces exactly $\mu$ from \eqref{rate}. Polynomial approximation of the exponent and its Euler derivative, followed by the exponential series, gives the two uniform limits needed in \eqref{var}.

\proofhead{The scalar tail identity}
Choose $u_k=w_k$ and $v_{ik}=T_k(z_i)$ with
\[
 T_k(z)=\frac{\sum_{j\ge k} b_j z^{j-k}}{b(z)} .
\]
All tests are analytic. The collective integrand summed over $k$ is $-2\sum_i\dot V(z_i)-\sum_k|w_k|^2$. In one coordinate we claim
\begin{equation}\label{tail}
 \sum_{k\ge1}\left(2\re(z^kT_k)-|T_k|^2\right)
   =\re(zb'/b)-\frac{\dot p}{2p}.
\end{equation}
Multiply by $p$. With $d_k=\sum_{j\ge k} b_j z^j$, the $k$th summand becomes $2\re(\bar b d_k)-|d_k|^2$. Each pair $b_j\bar b_l z^{j-l}$ occurs with total coefficient
\[
 \max(j,l)=\tfrac12(j+l)+\tfrac12|j-l|.
\]
The first part sums to $\re(\bar b zb')$. The second is $-\dot p/2$ since each Fourier mode of $p$ evolves with multiplier $-|j-l|$. The finite first absolute moment justifies these sums and uniform convergence of the integrated tests.

\proofhead{Cancellation}
The integrand of $\re\langle G,EG\rangle$ relative to $\mu$ is $\sum_i(-\gamma\dot V+\delta\re(zb'/b))(z_i)$. Subtract it from the limit of the left side of \eqref{var}. The difference is
\[
 -\tfrac12\int R_s\dd\mu-\gamma I_s\sum_{k\ge1}|w_k|^2
 =-\tfrac12 I_sL'(s)\le0 .
\]
Consequently $L$ increases weakly to zero. At a time with $L'=0$ the chosen tests exhaust the bound.

\subsection{The rough boundary and the first variation}\label{end}
For $z\in\T$ the logarithm series gives $V_s(z)=\int -\log|1-rz\bar y|\,\rho(y)\dd x_y$, where $x_y$ is the angle of $y$. Since $|z-y|\le2|1-rz\bar y|$, Young's inequality bounds the absolute integrand off $y=z$ by
\[
 \rho(y)\log 2+2|\rho(y)\log\rho(y)|+2|z-y|^{-1/2}.
\]
This has uniformly bounded integral. Thus $V_s$ stays bounded and tends pointwise to $U^\rho$. Integrating against $\rho$ at time $2s$ yields $\Phi_s$, so
\[
 \lim_{s\downarrow0}\Phi_s=\sum_{k\ge1}|m_k|^2/k=D(\rho)<\infty .
\]
Poisson averaging gives $p_s\to 2\pi\rho/N$ in $L^1(\omega)$. For $0<\delta<1$, use $|u^\delta-v^\delta|\le|u-v|^\delta$ and concavity to obtain $L^1$ convergence of the powers. At $\delta=0$ the powers are constant. Bounded convergence against the limiting density factor, followed by telescoping the product of one-variable factors, gives
\[
 \lim_{s\downarrow0}I_s=(2\pi)^{-\gamma N}Z_\gamma^{-1}A .
\]
The mass $A$ is positive since $\{\rho>0\}$ has positive measure and the diagonals are null. Hence $L(0+)=\log A-B_\gamma-\gamma D(\rho)\le0$. By \eqref{kl} we have the inequality. Equality holds precisely when $P=W/A$ and $L(s)=0$ for every $s>0$, by monotonicity and the limit at infinity.

\proofhead{Changing only one test}
Fix any positive time with $L'(s)=0$. In \eqref{var}, change just one test having positive coefficient, keep all the others, then let $m\to\infty$. Since the original sum attained the upper bound, this test $u$ maximises $\mathcal V(A_0,u)$, where $A_0=S_k$ or $z_i^k$. Vary by $t h$ and $it h$ for real $t$ and an arbitrary analytic test $h$. The linear terms must vanish, so
\begin{equation}\label{first}
 \int(A_0-\bar u)h\dd\mu=0.
\end{equation}
The collective equation therefore reads $\int S_k h\dd\mu=\bar w_k\int h\dd\mu$. This gives all frequencies at one fixed positive time. No differentiability of the initial density is needed.

\subsection{Recovering the parameters from equality}
Normalise $\mu$ to a probability measure and denote its expectation by $\mathbb E_s$. Its support is all of $\T^N$, since $G$ has no zeros and configurations with distinct coordinates have full measure.

\proofhead{Below two}
If $\delta>0$, subtract the separate equations \eqref{first} from the collective one. Testing against $h=\sum_i T_k(z_i)-w_k$ gives $\mathbb E_s|h|^2=0$. By continuity and full support $h$ vanishes everywhere, even on the diagonal. There $N T_k(z)=w_k$. Put $T_0=1$ and $w_0=N$. Subtract consecutive tails to obtain
\[
 (w_k-z w_{k+1})b(z)=N b_k,\qquad k\ge0.
\]
At $z=1,-1$, compare each equation with the one for $k=0$. Eliminating the two nonzero values of $b$ gives $Nw_{k+1}=w_1w_k$. Thus $w_k=N(w_1/N)^k$.

\proofhead{At two}
Only the collective equations remain. Let $e_j$ be the elementary symmetric functions of the $N$ coordinates, with $e_0=1$, $e_j=0$ for $j>N$. From $\mathbb E_s(S_k h)=\bar w_k \mathbb E_s(h)$ and Newton's identities we get, for every $j\ge1$,
\[
 j \mathbb E_s(e_j)=\sum_{k=1}^j(-1)^{k-1}\bar w_k \mathbb E_s(e_{j-k}).
\]
Let $\xi_1,\ldots,\xi_N$ now denote the roots with multiplicity of
$\sum_{j=0}^N(-1)^j \mathbb E_s(e_j) X^{N-j}$. The same recurrence holds with $\bar w_k$ replaced by $\sum_i \xi_i^k$. Its last coefficient is $\pm1$, hence induction gives $\bar w_k=\sum_i \xi_i^k$ for all $k$. We have used only linearity and the collective equations.

\proofhead{Removing the damping}
In the second case put $a_i=\bar\xi_i/r$, and in the first put $a_i=w_1/(Nr)$. In both cases $m_k=\sum_i a_i^k$. To exclude $|a|\ge1$, note that the space of sequences with $\sum_{k\ge1}|u_k|^2/k<\infty$ is stable under the forward shift $(Fu)_k=u_{k+1}$ since $1/k\le 2/(k+1)$. For a distinct value $a$ in the list apply
\[
 \prod_{c\ne a}(F-c)
\]
to $(m_k)$, with one factor for each other distinct value. The result is a nonzero multiple of $(a^k)$ if $a\ne0$. Finite energy rules out $|a|\ge1$, including the boundary. The measure $\sum_i K_{a_i}\dd\omega$ has the required modes and mass. Reality gives the opposite modes. Density of trigonometric polynomials then gives \eqref{eqmodel} for $\rho$. The normalised law already follows from \eqref{kl}.

\subsection{Attainment, with repetitions allowed}
We check both the vanishing of $L$ and the marginal of the proposed law. In \eqref{eqmodel} write $c_j=r a_j$. The logarithm series gives
\[
 V_s(z)=-\sum_j\log|1-c_j z|,\quad
 p_s(z)=\frac1N\sum_j K_{c_j}(z),\quad
 \Phi_s=-\sum_{j,l}\log|1-c_j\bar c_l|.
\]
The same expressions apply at $s=0$ because $|a_j|<1$.

\proofhead{A common parameter}
Suppose $c_j=c$. The circle map $F_c(z)=(z-\bar c)/(1-c z)$ has angular Jacobian $K_c$. Also
\[
 |F_c(z)-F_c(y)|=|z-y|\sqrt{K_c(z)K_c(y)} .
\]
Using $e^{2\gamma V_s}p_s^\delta=(1-|c|^2)^{-\gamma N}K_c^{1+\gamma(N-1)}$, change all variables by $F_c$. This gives $I_s=(1-|c|^2)^{-\gamma N^2}=\exp(\gamma\Phi_s)$. At $s=0$ the normalised law is the image of $L_\gamma$ by the inverse map in each coordinate. Each coordinate of $L_\gamma$ is uniform by rotation invariance. The summed marginal is therefore $N K_a\dd\omega$. Every disk automorphism has the form $F_c^{-1}\circ R$ for some $c\in\Disc$ and a rotation $R$, since removing the image of zero leaves a map fixing zero. A common rotation preserves $L_\gamma$. This identifies the common-parameter laws with all the images in Theorem~\ref{thm:one}.

\proofhead{Arbitrary lists at two}
Let $Q(z)=\prod_j(1-c_j z)$ and
\[
 f_j(z)=\frac1{1-c_j z}\prod_{l<j}\frac{z-\bar c_l}{1-c_l z}.
\]
These functions are orthogonal in $L^2(\omega)$ with squared norms $d_j=(1-|c_j|^2)^{-1}$. Indeed the preceding factors have unit modulus. For $i<j$, cancel the common factors and use evaluation at $\bar c_i$ against the kernel $(1-c_i z)^{-1}$. The remaining numerator vanishes there. Clearing denominators gives
\[
 \det(f_j(z_i))_{i,j}=\frac{\Delta(z)\prod_{l<j}(1-c_j\bar c_l)}
                               {\prod_i Q(z_i)} .
\]
To see the constant, the cleared columns have degree at most $N-1$. Their alternant is a constant times $\Delta$. Set $z_1=\bar c_1$, expand along the first row, and remove the factors $z_i-\bar c_1$ from the others. Induction gives the product, without dividing by differences of parameters.

Integrating the squared determinant gives $N!\prod_j d_j$ by the permutation expansion. Since $Z_1=N!$, this yields $I_s=e^{\Phi_s}$. Inserting $\sum_i h(z_i)$ in the same expansion forces the permutations to agree off the marked coordinate and hence everywhere. After normalisation the intensity is $\sum_j |f_j|^2/d_j=\sum_j K_{c_j}$ relative to $\omega$. Taking $s=0$ proves admissibility and the converse.

\subsection{The affine branch and strictness above two}
For $\gamma>1$ the deficit in \eqref{eq:T} is its value at $\gamma=1$ plus $(\gamma-1)$ times
\begin{equation}\label{slope}
 \mathcal S(P)=2\E_P H_N+N\log(2\pi)-D(\rho)+\Ent(\rho).
\end{equation}
This is nonnegative by the static logarithmic Lieb--Oxford inequality. Here is a direct check on the circle. Set $w=e^{2U^\rho}$ and take the Gram determinant $D_N(w)$ of $1,z,\ldots,z^{N-1}$ in $L^2(w\dd\omega)$. The permutation expansion gives $A_1^\rho=(2\pi)^N N!D_N(w)$. The bound for $A_1^\rho$ therefore says $\log D_N(w)\le D(\rho)$.

Let $K(z)$ be the sum of squared absolute values of any orthonormal basis of this polynomial space evaluated at $z$. Hadamard's inequality in that basis gives
\[
 |\Delta|^2\le D_N(w)\prod_i K(z_i),\qquad
 -2\E_P H_N\le D(\rho)+\int\rho\log K\,\dd x .
\]
The measure $wK\dd\omega$ has mass $N$. Comparing it by relative entropy with $\rho\dd x$ gives $\int\rho\log K\dd x\le\Ent(\rho)+N\log(2\pi)-2D(\rho)$, proving \eqref{slope} is nonnegative.

\proofhead{Two antipodal changes}
For finite interaction and entropy, equality at $\gamma>1$ would force both equality at one and $\mathcal S(P)=0$. Consequently $P$ is positive almost everywhere and minimises interaction at that marginal among admissible finite competitors. For $N\ge2$ let $T_i,T_j$ negate distinct coordinates. Write
\[
 m=\min(P,P\circ T_i,P\circ T_j,P\circ T_iT_j),\quad
 a=|z_i+z_j|,\quad b=|z_i-z_j|,\quad h=m(a-b)/2 .
\]
Each flip reverses $h$, so $\int h=0$ and every coordinate marginal of $h$ vanishes. Indeed, choose a flip leaving the tested coordinate fixed. Hence $P-h$ is a probability density with the same marginal. It lies between $0$ and $2P$, so its entropy and interaction are finite. Applying the two differences to $H_N$ cancels every pair except $(i,j)$, giving
\[
 4\int h H_N\dd x^N=\int m(a-b)(\log a-\log b)\dd x^N>0.
\]
For fixed $z_i$, at most four choices of $z_j$ give $ab=0$ or $a=b$, hence the exceptional set is null by Fubini. This contradicts minimality. For $N=1$, $P=\rho$ almost everywhere and the deficit is $\gamma$ times its value at one, giving exactly the single-parameter case.

\subsection{The line, extended integrals and sharpness}
Under the Cayley chart of Section~\ref{sec:pre}, write $P_\circ,\rho_\circ$ for the circle densities obtained from $P,\rho$ on the line. The omitted point $-1$ is null. Here $C(t)=(1+it)/(1-it)$ and $J(t)=2/(1+t^2)$. The identity
\[
 |C(t)-C(u)|=|t-u|\sqrt{J(t)J(u)}
\]
accounts for the entire correction. Let $A_J=\int\rho\log J$ on the line. The mass, summed marginal and product Jacobian give
\begin{align*}
 \Ent(P_\circ)&=\Ent(P)-A_J,&
 \Ent(\rho_\circ)&=\Ent(\rho)-A_J,\\
 \E_{P_\circ}H_N&=\E_P H_N-\tfrac{N-1}{2}A_J,&
 D(\rho_\circ)&=D(\rho)-NA_J .
\end{align*}
Thus the free-energy deficit is unchanged. The log moment makes $A_J$ finite. Conversely a circular profile is bounded and its pullback is dominated by a constant times $(1+t^2)^{-1}$. The pullback satisfies the required entropy and log moment bounds. This proves the line classification, including existence for every permitted list. In particular the chart pulls each Poisson measure back to a Cauchy measure. For the Gibbs law at two use $U^\rho(t)=U^{\rho_\circ}(C(t))+\tfrac N2\log J(t)+\tfrac12 A_J$. The factors from the chordal distances and the product Jacobian then give $|\Delta|^2\prod_i e^{2U^\rho(t_i)}$ up to normalisation on the line.

\proofhead{Infinite terms}
On the circle the negative parts of entropy and interaction are controlled by finite volume and $\ell\ge-\log2$. On the line,
\[
 \log_+|t-u|\le \log(1+|t|)+\log(1+|u|).
\]
For the negative entropy of $P$ use the product density $q$ of $N$ standard Cauchy variables. On $P\le1$, the inequality $-P\log P\le q/e+P|\log q|$ is integrable by the marginal log moment. The one-variable version applies to $\rho$. The change of variables for $D$ is justified by the circle bound in Section~\ref{end} and the same integrable corrections. The right sides of \eqref{eq:T} and \eqref{eq:Tp} are therefore finite. If a positive part on the left diverges the extended inequality is strict. All candidate circle laws are bounded and have finite interaction by integrability of the logarithmic singularity. Their line counterparts inherit finiteness.

\proofhead{Optimality above two}
Truncate the density $c(t)=1/(\pi(1+t^2))$ to $[-R,R]$ and renormalise to obtain $f_R$. Dominated convergence and the one-particle case give $\Ent(f_R)-D(f_R)\to-\log(2\pi)$. Take $N$ translates of $f_R$ with disjoint supports. Let $\rho_R$ be their sum and average their independent products over all permutations to obtain $P_R$. Disjointness gives
\[
 \Ent(\rho_R)=N\Ent(f_R),\qquad \Ent(P_R)=N\Ent(f_R)-\log(N!).
\]
All cross interactions cancel in $D(\rho_R)-2\E_{P_R}H_N=ND(f_R)$. The deficit is $\gamma N(\Ent(f_R)-D(f_R)+\log(2\pi))\to0$. Transport back to the circle. For $\gamma\le1$ the explicit extremisers already give sharpness.

\section{The exact deficit}\label{sec:exact}

We prove Theorem~\ref{thm:L}(c) by making two comparisons. First we replace the given law by the comonotone law without changing the density. The energy saved is $\GG(P)$. We then compute the energy of this law from the phase of its cumulative distribution. The resulting formula also gives a second proof of part~(a).

For $m\ge1$ let $e_m=e^{2\pi imF}$, which is a function of modulus one on $\X$, and
\[ N_-(m)=\sum_{k<0}|k|\,|\hat e_m(k)|^2\ \ (\X=\T),\qquad N_-(m)=\frac1\pi\iint_\HH|\partial_{\bar z}E_m|^2\dd x\dd y\ \ (\X=\R), \]
where $E_m$ is the bounded harmonic extension of $e_m$ to $\HH$. Finally, for $z\in\X$ and $l>0$ let $n_{z,l}$ be the number of indices $i$ with $x_i\in[z,z+l)$, let $Q(z,l)=\int_z^{z+l}\rho=\E_Pn_{z,l}$, let $b(u)=\{u\}(1-\{u\})$ with the fractional part $\{u\}$, and
\[ \GG(P)=\frac12\int_0^{L}\kappa(l)\int_\X\bigl[\Var_P(n_{z,l})-b(Q(z,l))\bigr]\dd z\dd l,\qquad
\begin{cases}L=\pi,\ \kappa(l)=\frac1{4\sin^2(l/2)}&(\X=\T),\\ L=\infty,\ \kappa(l)=l^{-2}&(\X=\R).\end{cases}\]
Since $n_{z,l}$ is an integer, $\Var_P(n_{z,l})\ge b(Q(z,l))$, so $\GG(P)\ge0$.

\subsection{An arbitrary law against the comonotone law}
\begin{lemma}\label{lem:win}
Let $\X=\T$, $\rho$ admissible of mass $N$ and $P$ a law with density $\rho$. Then in $(-\infty,\infty]$
\begin{equation}\label{eq:win}
\E_PH_N-\frac12D(\rho)=\frac12\Bigl[N\log2+\int_0^\pi\frac1{4\sin^2(l/2)}\int_\T\bigl(\Var_P(n_{z,l})-Q(z,l)\bigr)\dd z\dd l\Bigr].
\end{equation}
We have $\Var_P(n_{z,l})\ge b(Q(z,l))$, with equality for all $z,l$ if $P$ is the comonotone law.
\end{lemma}
\begin{proof}
On $(0,\pi]$ we have $g''(l)=\frac1{4\sin^2(l/2)}$, $g'(\pi)=0$, $g(\pi)=-\log2$, so $\int_0^\pi(l-u)_+g''(l)\dd l=g(u)+\log2$ for $0<u\le\pi$. For $l\le\pi$ the set of $z$ with $x,y\in[z,z+l)$ has measure $(l-d(x,y))_+$, where $d$ is the arc distance. Hence for a configuration $\sum_{i\neq j}(g(x_i-x_j)+\log2)=\int_0^\pi g''(l)\int_\T(n_{z,l}^2-n_{z,l})\dd z\dd l$, and $\iint\rho\rho(g+\log2)=\int_0^\pi g''\int_\T Q^2$. All integrands are nonnegative because $n$ is an integer. Take $\E_P$, use $\E_Pn^2=\Var_P(n)+Q^2$, and subtract the second quantity, which is finite. The constants give $-N(N-1)\log2+N^2\log2=N\log2$. With $q=\lfloor Q\rfloor$, $\E_P(n-q)(n-q-1)\ge0$ means $\Var_P(n)\ge(Q-q)(q+1-Q)=b(Q)$, with equality if and only if $n\in\{q,q+1\}$ almost surely.

For the comonotone law, $X$ pushes Lebesgue measure on $(0,N)$ to $\rho\dd x$ and $F(X(p))=p$. The laws of $X(t+k)$, $0\le k<N$, add up to this image, so the density is $\rho$. For an arc $[\alpha,\beta)$, $X(p)\in[\alpha,\beta)$ if and only if $p\in(F(\alpha),F(\beta))$ modulo $N$, up to a null set of $p$. So $n_{z,l}$ is almost surely the number of points of $t+\Z$ in an interval of length $Q\le N$, which is $\lfloor Q\rfloor$ or $\lceil Q\rceil$.
\end{proof}

\begin{lemma}\label{lem:uniq}
In the situation of Lemma \ref{lem:win}, if $\Var_P(n_{z,l})=b(Q(z,l))$ for almost every $(z,l)\in\T\times(0,\pi)$, then $\{x_1,\dots,x_N\}$ has the law of the comonotone configuration.
\end{lemma}
\begin{proof}
For $N=1$ the marginal already determines the quantile law. Let $N\ge2$. The laws of the $x_i$ have no atoms, so $n_{z',l'}\to n_{z,l}$ almost surely as $(z',l')\to(z,l)$. As $n\le N$ and $b,Q$ are continuous, equality holds for all arcs of length $\le\pi$, and for longer arcs by passing to complements. Hence $n_I=Q(I)$ almost surely whenever $Q(I)\in\Z$. Let $\pi_i=F(x_i)\in\R/N\Z$. Almost surely no $x_i$ lies in a closed interval on which $F$ is constant. So for an arc $J=[\alpha,\beta)$ of $\R/N\Z$ and $F(a)=\alpha$, $F(c)=\beta$ we have $\#\{i:\pi_i\in J\}=n_{[a,c)}$ almost surely, and the laws of the $\pi_i$ add up to Lebesgue measure. Therefore, almost surely, $\#[\alpha,\alpha+1)=1$ for all rational $\alpha$. Comparing $[\alpha,\alpha+1)$ with $[\alpha+\eps,\alpha+1+\eps)$ for rational $\eps\in(0,1)$ gives $\#[\alpha,\alpha+\eps)=\#[\alpha+1,\alpha+1+\eps)$. So the set $\{\pi_i\}$ is invariant under the shift by $1$ and has exactly one point $\tau$ in $[0,1)$, that is, $\{\pi_i\}=\{\tau+k\}_{0\le k<N}$. For Borel sets $A\subset[0,1)$, $\PP(\tau\in A)=\E\#(A)=|A|$. Finally $x_i=X(\pi_i)$ almost surely.
\end{proof}

Let $\mathcal V(\rho)$ be $\E H_N$ for the comonotone law. It is finite because $b(Q)-Q\le0$ in \eqref{eq:win}. By Lemma \ref{lem:win}, applied to $P$ and to the comonotone law, $\E_PH_N=\mathcal V(\rho)+\GG(P)$, and by Lemma \ref{lem:uniq} $\GG(P)=0$ if and only if $\{x_i\}$ has the law of the comonotone configuration. It remains to prove \eqref{eq:exact} for the comonotone law.

\subsection{The identity for the comonotone law on the circle}
For $0<r<1$ let $g_r(u)=-\log|1-re^{iu}|=\sum_{k\ge1}\frac{r^k}k\cos ku$, let $P_r(u)=\frac1{2\pi}\frac{1-r^2}{|1-re^{iu}|^2}$, let $\mathcal V_r=\E\sum_{i<j}g_r(x_i-x_j)$ for the comonotone law, $D_r=\iint\rho\rho g_r$, $N_-^r(m)=\sum_{k<0}|k|r^{|k|}|\hat e_m(k)|^2$ and
\[ R(x,y)=\frac{|e_1(x)-e_1(y)|}{|e^{ix}-e^{iy}|},\qquad B_r=\iint_{\T^2}\rho(x)P_r(x-y)\log R(x,y)\dd x\dd y .\]

\begin{proposition}\label{prop:r}
Let $0\le\rho\in L^1(\T)$, $\int\rho=N$. Then $B_r$ converges absolutely and
\begin{equation}\label{eq:r}
2\mathcal V_r-D_r=2\sum_{m\ge1}\frac{N^r_-(m)}{m^2}-B_r .
\end{equation}
\end{proposition}
\begin{proof}
\emph{Step 1.} Extend $X$ by $X(p+N)=X(p)+2\pi$ and let $S_k(t)=\sum_{j=0}^{N-1}e^{-ikX(t+j)}$, a bounded function of period $1$. As $X$ pushes $\mathrm d p$ to $\rho\dd x$ and $F(X(p))=p$,
\[ \int_0^1S_k(t)e^{2\pi imt}\dd t=\int_0^Ne^{-ikX(p)}e^{2\pi imp}\dd p=\int_\T\rho\,e_m\,e^{-ikx}\dd x=2\pi\widehat{(\rho e_m)}(k),\quad m\in\Z,\]
where $e_{-m}=\overline{e_m}$, $e_0=1$. For $m\ne0$, $\rho e_m=e_m'/(2\pi im)$ almost everywhere and $e_m$ is absolutely continuous, so
\begin{equation}\label{eq:coef}
2\pi\widehat{(\rho e_m)}(k)=\frac{k\,\hat e_m(k)}m .
\end{equation}
By Parseval's identity and $\hat e_{-m}(k)=\overline{\hat e_m(-k)}$,
\[\int_0^1|S_k|^2\dd t=\Bigl|\int\rho e^{-ikx}\Bigr|^2+\sum_{m\ge1}\frac{k^2}{m^2}\bigl(|\hat e_m(k)|^2+|\hat e_m(-k)|^2\bigr).\]
Now $\sum_{i,j}g_r(x_i-x_j)=\sum_{k\ge1}\frac{r^k}k|S_k(t)|^2$, $D_r=\sum_{k\ge1}\frac{r^k}k|\int\rho e^{-ikx}|^2$, and the terms $i=j$ contribute $Ng_r(0)=-N\log(1-r)$. By Tonelli's theorem
\begin{equation}\label{eq:step1}
2\mathcal V_r-D_r=\sum_{m\ge1}\frac1{m^2}\sum_{k\in\Z}|k|r^{|k|}|\hat e_m(k)|^2+N\log(1-r).
\end{equation}
The left side is finite, so the double series converges.

\emph{Step 2.} Write $|k|=k+2k_-$, $k_-=\max(-k,0)$. The part $2k_-$ gives $2\sum m^{-2}N_-^r(m)$. For the part $k$, by \eqref{eq:coef} and Parseval's identity,
\[ \sum_kk\,r^{|k|}|\hat e_m(k)|^2=2\pi m\sum_k\widehat{(\rho e_m)}(k)\,\overline{r^{|k|}\hat e_m(k)}=m\iint\rho(x)P_r(x-y)\,e^{2\pi im(F(x)-F(y))}\dd y\dd x ,\]
which is real. So $\sum_{m}\frac1{m^2}\sum_kkr^{|k|}|\hat e_m(k)|^2=\lim_{M\to\infty}\iint\rho(x)P_r(x-y)\,s_M\bigl(2\pi(F(x)-F(y))\bigr)\dd x\dd y$ with $s_M(\alpha)=\sum_{m\le M}\frac{\cos m\alpha}m$.

\emph{Step 3.} For $\alpha\notin2\pi\Z$, $s_M(\alpha)\to-\log|1-e^{i\alpha}|$, and $|s_M(\alpha)|\le1+\pi+\bigl|\log|1-e^{i\alpha}|\bigr|$: for $0<|\alpha|\le\pi$ and $n=\lfloor1/|\alpha|\rfloor$ the terms $m\le n$ contribute at most $1+\log_+\frac1{|\alpha|}\le1+|\log|1-e^{i\alpha}||$, and the others at most $\frac1{(n+1)|\sin(\alpha/2)|}\le\pi$ by Abel summation. The majorant is integrable, because $P_r$ is bounded and for every $y$
\begin{equation}\label{eq:cov}
\int_\T\rho(x)\bigl|\log|e_1(x)-e_1(y)|\bigr|\dd x=N\int_0^1\bigl|\log|1-e^{2\pi ip}|\bigr|\dd p<\infty .
\end{equation}
So the limit is $-\iint\rho(x)P_r(x-y)\log|e_1(x)-e_1(y)|\dd x\dd y$.

\emph{Step 4.} By Parseval's identity $\int_\T P_r(u)\log|1-e^{iu}|\dd u=-\sum_{k\ge1}\frac{r^k}k=\log(1-r)$. Therefore $\iint\rho(x)P_r(x-y)\log|e_1(x)-e_1(y)|=N\log(1-r)+B_r$, and \eqref{eq:step1} becomes \eqref{eq:r}.
\end{proof}

\begin{proposition}\label{prop:lim}
If $\rho$ is admissible, then $B_r\to\int_\T\rho\log(2\pi\rho)\dd x$ as $r\to1$.
\end{proposition}
\begin{proof}
Let $M\rho(x)=\sup_{0<h\le\pi}\frac1{2h}\int_{x-h}^{x+h}\rho$. By the weak $(1,1)$ bound for the maximal function, $\int_\T(M\rho)^{1/2}<\infty$.

\emph{Upper bound for $R$.} For $|x-y|\le\pi$ we have $|e_1(x)-e_1(y)|\le2\pi|F(x)-F(y)|\le4\pi|x-y|M\rho(x)$ and $|e^{ix}-e^{iy}|\ge\frac2\pi|x-y|$, so $R(x,y)\le2\pi^2M\rho(x)$.

\emph{Small values of $R$.} We claim that
\begin{equation}\label{eq:neg}
\iint\rho(x)P_r(x-y)R(x,y)^{-1/2}\dd x\dd y\le C_\rho:=8\pi N\int_\T(M\rho)^{1/2}\qquad(\tfrac12\le r<1).
\end{equation}
Let $\eps=1-r$. From $|1-re^{iu}|^2=\eps^2+4r\sin^2\frac u2\ge\eps^2+\frac{2u^2}{\pi^2}$ we get $P_r(u)\le\min\{\frac1{\pi\eps},\frac{\pi\eps}{2u^2}\}$. Fix $y$ and split $\{|x-y|\le\pi\}$ into $\{|x-y|\le\eps\}$ ($j=0$) and $\{2^{j-1}\eps<|x-y|\le2^j\eps\}$ ($j\ge1$). On the $j$-th piece $P_r\le2\pi4^{-j}/\eps$ and $|e^{ix}-e^{iy}|^{1/2}\le(2^j\eps)^{1/2}$. With $h=\min(2^j\eps,\pi)$ and $m=\int_{|x-y|\le h}\rho\le2hM\rho(y)$, $m\le N$, the substitution $p=F(x)$ gives
\[ \int_{|x-y|\le h}\rho(x)|e_1(x)-e_1(y)|^{-1/2}\dd x=\int_I|2\sin\pi(p-F(y))|^{-1/2}\dd p\le\sqrt2Nm^{1/2},\]
where $I$ is an interval of length $m$. Indeed $|2\sin\pi s|\ge4\dist(s,\Z)$, on an interval of length $\lambda\le1$ we have $\int\dist(s,\Z)^{-1/2}\dd s\le2\int_0^{\lambda/2}s^{-1/2}\dd s=2\sqrt2\lambda^{1/2}$, and $I$ is a union of $\lceil m\rceil\le N$ intervals of length at most $\min(m,1)$. So the $j$-th piece contributes at most $\frac{2\pi4^{-j}}\eps(2^j\eps)^{1/2}\sqrt2N(2\cdot2^j\eps M\rho(y))^{1/2}=4\pi N2^{-j}M\rho(y)^{1/2}$. Sum over $j$ and integrate over $y$.

\emph{Conclusion.} For $K>0$ write $\log R=\max(\log R,-K)-(-K-\log R)_+$. Since $s_+\le2e^{s/2}$, the last term is at most $2e^{-K/2}R^{-1/2}$. Hence $|B_r-B_r^K|\le2C_\rho e^{-K/2}$, where $B_r^K=\iint\rho(x)P_r(x-y)\max(\log R(x,y),-K)\dd x\dd y$. For almost every $x$, $F$ is differentiable at $x$ with $F'(x)=\rho(x)$ and $M\rho(x)<\infty$; then $y\mapsto\max(\log R(x,y),-K)$ is bounded and tends to $\max(\log2\pi\rho(x),-K)$ as $y\to x$. As $P_r$ is an approximate identity, the inner integral over $y$ converges to this value. It lies between $-K$ and $\log_+(2\pi^2M\rho(x))$. The inequality $st\le s\log s-s+e^t$ with $s=\rho$, $t=\frac12\log_+(2\pi^2M\rho)$ shows $\rho\log_+(2\pi^2M\rho)\in L^1$. By dominated convergence $B_r^K\to\int\rho\max(\log2\pi\rho,-K)$, and $K\to\infty$ finishes the proof.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:L}\textup{(c)}, $\X=\T$]
By the bounds $-\log2\le g_r\le g+\log2$ in the proof of Lemma \ref{lem:pot} and dominated convergence, $D_r\to D(\rho)$ and $\mathcal V_r\to\mathcal V(\rho)$ as $r\to1$. By monotone convergence $\sum m^{-2}N_-^r(m)\to\sum m^{-2}N_-(m)$. So \eqref{eq:r} and Proposition \ref{prop:lim} give $2\mathcal V(\rho)-D(\rho)=2\sum m^{-2}N_-(m)-\int\rho\log(2\pi\rho)$, and the sum is finite because the other terms are. Together with $\E_PH_N=\mathcal V(\rho)+\GG(P)$ this is \eqref{eq:exact}.
\end{proof}

\begin{remark}
Formula \eqref{eq:exact} contains \eqref{eq:L}, and it gives the equality cases again. If $N_-(1)=0$, then the Poisson extension of $e_1$ is holomorphic in $\Disc$, continuous on the closed disk, and of modulus one on the boundary, hence a finite Blaschke product, whose degree is $\int\rho=N$. Conversely, if $e_1=cB$ is a Blaschke product, then $e_m=c^mB^m$ has only nonnegative frequencies and all $N_-(m)$ vanish.
\end{remark}

\subsection{The line}
\begin{proof}[Proof of Theorem \ref{thm:L}\textup{(c)}, $\X=\R$]
Let $\varphi$ and $\tilde\rho$ be as in Lemma \ref{lem:transfer}, and let $\tilde F$ be the distribution function of $\tilde\rho$ with base point $-\pi$. Then $\tilde F\circ\varphi=F$ and $e_m=\tilde e_m\circ\varphi$. So $E_m=\tilde E_m\circ\varphi$, where $\varphi$ also denotes the conformal map $\HH\to\Disc$ and $\tilde E_m$ is the Poisson extension of $\tilde e_m$. On the disk $\partial_{\bar w}\tilde E_m=\sum_{k<0}|k|\hat{\tilde e}_m(k)\bar w^{|k|-1}$ and $\frac1\pi\iint_\Disc|\partial_{\bar w}\tilde E_m|^2=\sum_{k<0}|k||\hat{\tilde e}_m(k)|^2$. The integral $\iint|\partial_{\bar z}E|^2$ is invariant under conformal maps. So $N_-(m)$ is the same number for $\rho$ and $\tilde\rho$. The comonotone laws correspond to each other. By Lemma \ref{lem:transfer} and the case $\X=\T$, \eqref{eq:exact} holds for the comonotone law on $\R$, with $\GG=0$, and it remains to show
\begin{equation}\label{eq:GR}
\E_PH_N-\mathcal V(\rho)=\frac12\int_0^\infty\frac{\mathrm dl}{l^2}\int_\R\bigl[\Var_P(n_{z,l})-b(Q(z,l))\bigr]\dd z .
\end{equation}
For $L>0$ let $w_L(u)=\int_0^L(l-|u|)_+l^{-2}\dd l=\bigl(\log\frac L{|u|}-1+\frac{|u|}L\bigr)\one_{|u|<L}$. As in Lemma \ref{lem:win}, $\E_P\sum_{i\ne j}w_L(x_i-x_j)=\int_0^Ll^{-2}\int_\R\E_P(n^2-n)\dd z\dd l$ and $\E_P(n^2-n)=\Var_P(n)+Q^2-Q$. The function $w_L+1-\log L$ is non-increasing in $L$, since its derivative in $L$ is $-L^{-2}\min(|u|,L)$, and it tends to $-\log|u|$. Also $0\le w_1(u)+1+\log|u|\le1+\log_+|u|$. If $\E_P\sum_{i\ne j} w_1=\infty$, both sides of \eqref{eq:GR} are $+\infty$, because $\mathcal V(\rho)$ is finite. Otherwise monotone convergence, for $P$ and for the comonotone law $P_0$, gives
\[ \E_PH_N-\mathcal V(\rho)=\lim_{L\to\infty}\frac12(\E_P-\E_{P_0})\sum_{i\ne j}w_L=\lim_{L\to\infty}\frac12\int_0^L\frac{\mathrm dl}{l^2}\int_\R\bigl[\Var_P(n_{z,l})-b(Q(z,l))\bigr]\dd z ,\]
where we used $\Var_{P_0}(n)=b(Q)$ as in Lemma \ref{lem:win}. The integrand is nonnegative. If $\GG(P)=0$, the image of $P$ on $\T$ has the same energy as the comonotone law there, hence $\{x_i\}$ has the law of the comonotone configuration.
\end{proof}

\section{Consequences}\label{sec:cons}

\subsection{Partition functions in an external field}

\begin{corollary}\label{cor:Z}
Let $0<\beta\le2$, $N\ge1$, let $V:\X\to(-\infty,\infty]$ be measurable, finite on a set of positive measure, and $Z_{N,\beta}(V)=\int_{\X^N}|\Delta(x)|^\beta\prod_ie^{-\beta V(x_i)}\dd x$. Then
\begin{equation}\label{eq:Z}
\log Z_{N,\beta}(V)\ \le\ -\inf_\rho\Bigl\{\frac\beta2D(\rho)+\beta\int V\rho+\Bigl(1-\frac\beta2\Bigr)\Ent(\rho)\Bigr\}+c_N(\beta),
\end{equation}
the infimum being over all bounded densities of mass $N$ with bounded support on which $V$ is bounded.
\end{corollary}
The constant is optimal on both spaces by Remark~\ref{rem:Zsharp}.

\begin{proof}
Put $\gamma=\beta/2$. Let $W=|\Delta|^\beta\prod_ie^{-\beta V(x_i)}$, $A_n=\{x\in\X:|x|\le n,\ |V(x)|\le n\}$ (for $\X=\T$ omit the first condition) and $W_n=W\prod_i\one_{A_n}(x_i)$. For large $n$ the set $A_n$ has positive measure and $0<\int W_n<\infty$. The probability density $P_n=W_n/\int W_n$ is bounded, and its one-particle density $\rho_n$ is bounded and supported in the bounded set $A_n$. Since $\log P_n=-\beta H_N-\beta\sum V(x_i)-\log\int W_n$ on the support of $P_n$,
\[ \log\int W_n=-\Bigl[\beta\,\E_{P_n}H_N+\Ent(P_n)+\beta\int V\rho_n\Bigr]\le-\Bigl[\gamma D(\rho_n)+(1-\gamma)\Ent(\rho_n)+\beta\int V\rho_n\Bigr]+c_N(\beta)\]
by Theorems~\ref{thm:one} and \ref{thm:T}. The bracket is at least the infimum in \eqref{eq:Z}. By monotone convergence $\int W_n\to Z_{N,\beta}(V)$. \end{proof}

\begin{remark}\label{rem:Zsharp}
Let $\X=\T$ and $V=0$. As $D\ge0$ and $\Ent(\rho)\ge N\log\frac N{2\pi}$, the infimum in \eqref{eq:Z} is $(1-\gamma)N\log\frac N{2\pi}$, attained at the uniform density. The right side of \eqref{eq:Z} with $c_N(\beta)$ is $N\log2\pi+\log Z_\gamma(N)=\log Z_{N,\beta}(0)$. By transfer, there is also equality on $\R$ for $\beta V(x)=(\gamma(N-1)+1)\log(1+x^2)$, the Cauchy ensemble. Here equality on the line refers to the value of the infimum. The Cauchy density has unbounded support. Its normalised truncations to $[-R,R]$ approach that value by absolute integrability of the entropy, potential and interaction terms.
\end{remark}

\subsection{Exchange energy of Slater determinants}
Let $\phi_1,\dots,\phi_N$ be orthonormal in $L^2(\X)$, $\Psi=(N!)^{-1/2}\det(\phi_i(x_j))$, $\Gamma(x,y)=\sum_i\phi_i(x)\overline{\phi_i(y)}$, $\rho(x)=\Gamma(x,x)$.

\begin{proposition}\label{prop:exch}
Let $\rho$ be admissible. Then
\begin{align}
\iint_{\X^2}|\Gamma(x,y)|^2\,\ell(x,y)\dd x\dd y&\le\int_\X\rho\log\rho\dd x+N\log2\pi,\label{eq:exch}\\
\iint_{\X^2}|\Gamma(x,y)|^2\,\ell(x,y)\dd x\dd y&\le\Ent(|\Psi|^2)+N\log2\pi+\log N!.\label{eq:exch2}
\end{align}
For $N=1$ both are the logarithmic HLS inequality. For $\X=\R$ the constant $\log2\pi$ per particle in \eqref{eq:exch} is optimal for every $N$, and it is not attained for $N\ge2$. In \eqref{eq:exch2} there is equality if the $\phi_i$ span the space $\{q(e^{ix})/Q(e^{ix}):\deg q<N\}$ $(\X=\T)$ with $Q(z)=\prod_{j=1}^N(1-\overline{a_j}z)$, $a_j\in\Disc$.
\end{proposition}
\begin{proof}
For $P=|\Psi|^2$ the density is $\rho$ and $\E_PH_N=\frac12D(\rho)-\frac12\iint|\Gamma|^2\ell$. The last integral converges absolutely, because $|\Gamma(x,y)|^2\le\rho(x)\rho(y)$. Now \eqref{eq:exch} is \eqref{eq:L} and \eqref{eq:exch2} is \eqref{eq:T} with $\beta=2$; since $|\Psi|^2$ is bounded by $\prod\rho(x_i)$ (Hadamard), $\Ent(|\Psi|^2)<\infty$. By Theorem \ref{thm:L}(b) a law with equality in \eqref{eq:L} is carried by a Lebesgue null set if $N\ge2$, so \eqref{eq:exch} is strict. For the optimality let $\X=\R$, let $\varphi\ge0$ be a normalised function with compact support and $\phi_j(x)=\varphi(x-jR)$. For large $R$ the supports are disjoint, $\iint|\Gamma|^2\ell=N\,D(\varphi^2)$ and $\Ent(\rho)=N\,\Ent(\varphi^2)$. Let $\varphi^2$ run through normalised truncations of the Cauchy density $c_i$. Then $D(\varphi^2)-\Ent(\varphi^2)\to\log2\pi$. The last claim is the equality case of Theorem \ref{thm:T} for $\beta=2$: if the $\phi_i$ span this space, then $|\Psi|^2=C|\Delta|^2\prod_i|Q(e^{ix_i})|^{-2}$, and $|Q|^{-2}=e^{2U^{\rho'}}$ with $\rho'=\sum p_{a_j}$ by \eqref{eq:Upa}. By Lemma \ref{lem:model} $\rho'$ is the density of $|\Psi|^2$.
\end{proof}

\subsection{Random matrices with given mean density}
For a Hermitian $N\times N$ matrix $H$ with eigenvalues $\lambda_i$ let $\disc(H)=\prod_{i<j}(\lambda_i-\lambda_j)^2$.

\begin{theorem}\label{thm:M}
Let $H$ be a random Hermitian $N\times N$ matrix with any law, whose mean density of eigenvalues $\rho$, $\int\rho=N$, is an admissible density on $\R$. Then
\begin{equation}\label{eq:M}
\E\log\disc(H)\le\int_\R\rho\log(2\pi\rho)\dd x+\iint_{\R^2}\rho(x)\rho(y)\log|x-y|\dd x\dd y .
\end{equation}
Equality holds if and only if the eigenvalues of $H$ have the same joint law, as a random set, as those of $H_0+t\,vv^*$, where $H_0$ is a fixed Hermitian matrix, $v$ is a fixed cyclic vector for $H_0$, and $t$ is a random variable with density $\frac1{\pi(1+t^2)}$. In this case $\rho=\sum_jc_{z_j}$, where $z_1,\dots,z_N$ are the eigenvalues of $H_0+i\,vv^*$.
\end{theorem}
\begin{proof}
The inequality is \eqref{eq:L} for the law of the eigenvalues in a random order. By Theorem \ref{thm:L}(b) we have to identify the level sets of the functions $B(x)=\prod_j\frac{x-z_j}{x-\overline{z_j}}$, $z_j\in\HH$.

Let $H_0,v$ be given, $v$ cyclic, and $m(x)=v^*(H_0-x)^{-1}v$. By the formula for rank-one perturbations $\det(H_0+\tau vv^*-x)=\det(H_0-x)(1+\tau m(x))$ for $\tau\in\C$. The eigenvalues $z_j$ of $H_0+ivv^*$ are in $\HH$: if $(H_0+ivv^*)u=zu$, $\|u\|=1$, then $\im z=|v^*u|^2$, and $v^*u=0$ would make $u$ an eigenvector of $H_0$ orthogonal to $v$. So
\[ B(x):=\prod_j\frac{x-z_j}{x-\overline{z_j}}=\frac{\det(H_0+ivv^*-x)}{\det(H_0-ivv^*-x)}=\frac{1+im(x)}{1-im(x)} .\]
For real $t\ne0$ the eigenvalues of $H_0+tvv^*$ are the solutions of $m(x)=-1/t$, because the matrices $H_0$ and $H_0+tvv^*$ have no common eigenvalue. So they are the solutions of $B(x)=\frac{1-i/t}{1+i/t}=\frac{t-i}{t+i}$. If $t$ has the Cauchy density, $\frac{t-i}{t+i}$ is uniformly distributed on the unit circle.

Conversely, let $z_1,\dots,z_N\in\HH$ be given and write $\prod_j(x-z_j)=A(x)-iG(x)$ with real polynomials $A,G$, $\deg A=N$, $\deg G\le N-1$, $A$ monic. $A$ and $G$ have no common zero, since it would be a zero of $\prod(x-z_j)$ and of $\prod(x-\overline{z_j})$. With $f=G/A$ we have $B=\frac{1-if}{1+if}$, and $|B|<1$ on $\HH$ means $\im f<0$ on $\HH$. A rational function with this property that vanishes at infinity has the form $f(x)=\sum_k\frac{r_k}{x-a_k}$ with $r_k>0$ and distinct real $a_k$ (the poles in $\C$ are real and simple with positive residues), and there are $N$ of them because $\deg A=N$. Let $H_0=\operatorname{diag}(a_k)$, $v=(\sqrt{r_k})_k$, a cyclic vector. Then $m=-f$ and $B=\frac{1+im}{1-im}$.
\end{proof}

The same bound holds for random unitary matrices, with the chordal distance and $\X=\T$. For the Haar measure on $U(N)$ we have $\rho=\frac N{2\pi}$, $D(\rho)=0$, and the right side is $N\log N$. By differentiating \eqref{eq:dyson} at $\gamma=1$, $\E\log|\Delta|^2=N\psi(N+1)-N\psi(2)$ with the digamma function $\psi$. So Haar unitary matrices miss the bound by $N(\log N-\psi(N+1)+\psi(2))=(1-\gamma_E)N-\frac12+O(1/N)$, with $1-\gamma_E=0.4228$.

\subsection{A discriminant inequality and Kantorovich potentials}\label{sec:disc}
\begin{theorem}\label{thm:disc}
\begin{enumerate}
\item Let $a_1,\dots,a_N\in\Disc$, $B(z)=\prod_j\frac{z-a_j}{1-\overline{a_j}z}$, and let $\zeta_1,\dots,\zeta_N$ be complex numbers of modulus one. Then
\begin{equation}\label{eq:discT}
\prod_{i<j}|\zeta_i-\zeta_j|^2\ \prod_{j,l=1}^N|1-\overline{a_j}a_l|\ \le\ \prod_{i=1}^N\Bigl[\sum_{j=1}^N\frac{1-|a_j|^2}{|\zeta_i-a_j|^2}\ \prod_{j=1}^N|\zeta_i-a_j|^2\Bigr].
\end{equation}
\item Let $z_1,\dots,z_N\in\HH$, $B(x)=\prod_j\frac{x-z_j}{x-\overline{z_j}}$ and $x_1,\dots,x_N\in\R$. Then
\begin{equation}\label{eq:discR}
\prod_{i<j}|x_i-x_j|^2\ \prod_{j,l=1}^N|z_j-\overline{z_l}|\ \le\ \prod_{i=1}^N\Bigl[\sum_{j=1}^N\frac{2\im z_j}{|x_i-z_j|^2}\ \prod_{j=1}^N|x_i-z_j|^2\Bigr].
\end{equation}
\end{enumerate}
Equality holds if and only if the points $\zeta_i$, respectively $x_i$, are distinct and $B$ takes the same value at all of them.
\end{theorem}
\begin{proof}
Let $\rho=\sum p_{a_j}$, respectively $\rho=\sum c_{z_j}$. We claim that both inequalities are
\begin{equation}\label{eq:kanto}
H_N(x)\ge\sum_{i=1}^Nu(x_i),\qquad u=U^\rho-\frac12\log(2\pi\rho)-\frac{D(\rho)}{2N}.
\end{equation}
On $\T$ this follows from $U^\rho(x)=-\sum_j\log|e^{ix}-a_j|$, see \eqref{eq:Upa}, and $D(\rho)=\log D_N(e^{2U^\rho})=-\sum_{j,l}\log|1-\overline{a_j}a_l|$, see Corollary \ref{cor:S} and \eqref{eq:cauchydet}. Inequality \eqref{eq:kanto} is \eqref{eq:had} with $w=e^{2U^\rho}$, since $K_w(x,x)=2\pi\rho(x)/w(x)$ by Lemma \ref{lem:model}, and \eqref{eq:model} gives the equality cases. On $\R$, harmonicity gives $U^\rho(x)=-\sum_j\log|x-z_j|$ and $D(\rho)=-\sum_{j,l}\log|z_j-\overline{z_l}|$. Let $\varphi,J,\tilde\rho$ be as in Lemma \ref{lem:transfer}. By \eqref{eq:conf}, $U^\rho=U^{\tilde\rho}\circ\varphi+\frac N2\log J+\frac{A_J}2$, and $\log2\pi\rho=\log2\pi\tilde\rho\circ\varphi+\log J$, $D(\rho)=D(\tilde\rho)+NA_J$. So $u=\tilde u\circ\varphi+\frac{N-1}2\log J$, and \eqref{eq:kanto} on $\R$ is \eqref{eq:kanto} on $\T$ plus \eqref{eq:conf} summed over the pairs.
\end{proof}

For $a_j=0$, \eqref{eq:discT} is the classical bound $\prod_{i<j}|\zeta_i-\zeta_j|^2\le N^N$. In the language of optimal transport, \eqref{eq:kanto} says that for a basic density $\rho$ the function $u$ is a Kantorovich potential for the $N$-marginal problem with cost $\sum_{i<j}\ell(x_i,x_j)$: the sum $\sum_iu(x_i)$ is below the cost everywhere and equal to it on the support of the optimal plan. Up to a constant, $u$ is the derivative with respect to $\rho$ of the right side of \eqref{eq:L}. We have such an explicit formula only for basic densities.

\subsection{Ground states on the circle}
For a continuous $V:\T\to\R$ let $\mathcal E_N(V)=\min_{x\in\T^N}\bigl[H_N(x)+\sum_iV(x_i)\bigr]$. For a smooth positive density $\rho$ of mass $N$ on $\T$ let
\[ V_\rho=\tfrac12\log(2\pi\rho)-U^\rho,\qquad \eps(\rho)=\frac{2\sum_{k\ge1}k\,|\hat e_1(-k)|}{\min2\pi\rho},\qquad e_1=e^{2\pi iF}.\]

\begin{proposition}\label{prop:ground}
$-\frac12D(\rho)-\frac N2\log(1+\eps(\rho))\le\mathcal E_N(V_\rho)\le-\frac12D(\rho)+\sum_{m\ge1}m^{-2}N_-(m)$.
\end{proposition}
\begin{proof}
\emph{Upper bound.} The minimum is at most the mean over the comonotone law of $\rho$. By \eqref{eq:exact} this mean is $\frac12D(\rho)-\frac12\int\rho\log2\pi\rho+\sum m^{-2}N_-(m)+\int\rho V_\rho$, which is the right side.

\emph{Lower bound.} Let $w=e^{2U^\rho}$. By \eqref{eq:had}, Corollary \ref{cor:S} and $K_w(x,x)=2\pi\rho_w(x)/w(x)$,
\[ H_N(x)\ge-\tfrac12D(\rho)-\tfrac12\sum_i\log2\pi\rho_w(x_i)+\sum_iU^\rho(x_i)=-\tfrac12D(\rho)-\sum_iV_\rho(x_i)-\tfrac12\sum_i\log\frac{\rho_w(x_i)}{\rho(x_i)} .\]
So it suffices to prove
\begin{equation}\label{eq:rhow}
2\pi\rho_w(x)\le2\pi\rho(x)+2\sum_{k\ge1}k|\hat e_1(-k)| .
\end{equation}
Let $\phi=2U^\rho$ and $\mathcal S(z)=\exp(-\sum_{k\ge1}\hat\phi(k)z^k)$, a function without zeros on the closed disk, holomorphic in $\Disc$ and smooth up to the boundary. On $\T$, $w=|\mathcal S|^{-2}$. The function $e^{iNx}\overline{\mathcal S}/\mathcal S$ has modulus one, and the derivative of its argument is $N+2\re\sum_{k\ge1}k\hat\phi(k)e^{ikx}=2\pi\rho(x)$ by Lemma \ref{lem:pot}. So $e_1=c\,e^{iNx}\overline{\mathcal S}/\mathcal S$ with a constant $c$. In $L^2(\frac{\mathrm dx}{2\pi})$ let $\Pi$ be the projection onto the span of $e^{ikx}$, $k\ge0$, and $\Pi^\perp=1-\Pi$. Let $R=e_1\Pi\overline{e_1}$, a projection. Let $E$ be the space of the functions $q/\mathcal S$ with a polynomial $q$ of degree $<N$, and $K$ the projection onto $E$. The kernel of $K$ on the diagonal is $K_w(x,x)w(x)=2\pi\rho_w(x)$. We have $E\subset\ran\Pi$, and $\overline{e_1}q/\mathcal S=\overline c\,(e^{-iNx}q)/\overline{\mathcal S}$ has only negative frequencies, so $E\subset\ran(1-R)$. So $\Pi(1-R)\Pi$, an operator between $0$ and $1$, is the identity on $E$. Therefore it commutes with $K$, and $K\le\Pi(1-R)\Pi$. From
\[ \Pi-\Pi R\Pi=(\Pi-R)+\Pi^\perp R+R\Pi^\perp-\Pi^\perp R\Pi^\perp \]
we read off the diagonal of the kernel. $\Pi-R$ has the smooth kernel $\frac{1-e_1(x)\overline{e_1(y)}}{1-e^{i(x-y)}}$, with the value $2\pi\rho(x)$ on the diagonal. The last term is $\le0$. The kernel of $R\Pi^\perp$ on the diagonal is $e_1(x)\sum_{n\ge1}e^{inx}\,\Pi(\overline{e_1}e^{-in\,\cdot})(x)$, and $|\Pi(\overline{e_1}e^{-in\,\cdot})|\le\sum_{k\ge n}|\hat e_1(-k)|$. Sum over $n$ to get \eqref{eq:rhow}. (All kernels are continuous, because $e_1$ is smooth.)
\end{proof}

For basic densities $\eps(\rho)=0$ and $N_-(m)=0$. For $\rho=Nr$ with a fixed positive real analytic $r$ the error terms are exponentially small in $N$: there is $y_0>0$ with $|e_1(x+iy)|\le e^{-\pi Ny\min r}$ for $0\le y\le y_0$ and all $N$. Shifting the contour gives $|\hat e_m(-k)|\le e^{-ky_0-\pi mNy_0\min r}$ for $k,m\ge1$, since $e_m=e_1^m$. So $\mathcal E_N(V_\rho)=-\frac12D(\rho)+O(e^{-cN})$ with $c>0$. The constants can be chosen uniformly for densities $r$ in a small complex neighbourhood of a given one. This concerns the potentials $V_\rho$, which depend on $N$. For a prescribed potential $NQ$ the result is an expansion.

\begin{corollary}\label{cor:exp}
Let $Q$ be real analytic on $\T$, let $|\mathsf D|$ be the multiplier $|k|$, and assume that $r_0=\frac1{2\pi}-\frac1\pi|\mathsf D|Q>0$. Then $r_0$ minimises $r\mapsto\frac12D(r)+\int Qr$ over the probability densities on $\T$. With $I_Q$ the minimum,
\[ \mathcal E_N(NQ)=N^2I_Q-\frac N2\log(2\pi N)-\frac N2\int_\T r_0\log r_0\dd x-\frac12\sum_{k\ge1}k\,\bigl|\widehat{(\log r_0)}(k)\bigr|^2+O\Bigl(\frac1N\Bigr).\]
\end{corollary}
\begin{proof}
Write $\langle f\rangle=\hat f(0)$. By Lemma \ref{lem:pot} $U^r=\pi|\mathsf D|^{-1}(r-\langle r\rangle)$. So $U^{r_0}=\langle Q\rangle-Q$, and $r_0$ is the minimiser because $D(r-r_0)\ge0$. Hence $D(r_0)=\langle Q\rangle-\int Qr_0$ and $I_Q=\langle Q\rangle-\frac12D(r_0)$. Define real analytic functions $\sigma_0,\sigma_1$ of mean zero by $U^{\sigma_0}=\frac12(\log r_0-\langle\log r_0\rangle)$, $U^{\sigma_1}=\frac12(\sigma_0/r_0-\langle\sigma_0/r_0\rangle)$, and let $\rho=Nr_0+\sigma_0+\sigma_1/N$, positive for large $N$. Then, uniformly on $\T$,
\[ V_\rho=NQ+C_N+O(N^{-2}),\qquad C_N=\tfrac12\log(2\pi N)-N\langle Q\rangle+\tfrac12\langle\log r_0\rangle+\tfrac1{2N}\langle\sigma_0/r_0\rangle .\]
By Proposition \ref{prop:ground} and the uniformity of the constants, $\mathcal E_N(NQ)=-\frac12D(\rho)-NC_N+O(N^{-1})$. Now $D(\rho)=N^2D(r_0)+2N\int U^{\sigma_0}r_0+D(\sigma_0)+2\int U^{\sigma_1}r_0+O(N^{-1})$, where $\int U^{\sigma_0}r_0=\frac12\int r_0\log r_0-\frac12\langle\log r_0\rangle$, $\int U^{\sigma_1}r_0=-\frac12\langle\sigma_0/r_0\rangle$, and by \eqref{eq:Dfourier} $D(\sigma_0)=\sum_{k\ge1}k|2\widehat{U^{\sigma_0}}(k)|^2=\sum_{k\ge1}k|\widehat{(\log r_0)}(k)|^2$. Add up.
\end{proof}
The terms of order $N^2$, $N\log N$ and $N$ have the same form as in the result of \cite{SS15} for potentials on the real line.

\section{Stability and separating profiles}\label{sec:stab}
We use the deficits in \eqref{eq:L} and \eqref{eq:T}. Theorems~S8 and~S9 of the supplement treat \eqref{eq:Tp} below two.
\newcommand{\W}{\mathcal W}
\subsection{Two quantitative bounds}
Fix $N\ge1$ and set $H=H_N$. In this section $\delta$ denotes the static deficit.

Let $P$ have admissible density $\rho$ and finite energy. For the free energy statements assume also that $P$ has a joint density with finite entropy.
Write
\[
 \delta=\E_P H-\tfrac12 D(\rho)+\tfrac12\Ent(\rho)+\tfrac N2\log(2\pi).
\]
A basic density $\sigma$ is a sum of $N$ Poisson kernels of mass one, or of $N$ Cauchy densities on the line. Write $C_\sigma$ for the unordered equality law of Theorem \ref{thm:L}(b). For a signed difference, $D(\rho-\sigma)$ denotes the same double integral with $\rho-\sigma$ in both slots. Use $\KL(f\Vert g)=\int f\log(f/g)$ at equal mass. Let $\W$ be the least expected mean matched arc distance between unordered configurations, over couplings of their laws. On the line measure this distance \emph{after} $x\mapsto 2\arctan x$. No first moment on the line is assumed. Put $A=2^N$ and $R(s)=As/(1-2As)$ for $0\le s<1/(2A)$.

\begin{theorem}[Density and configuration stability]\label{thm:density}
If $2A\delta<1$, there is a basic $\sigma$ such that
\begin{align}
 D(\rho-\sigma)&\le R(\delta),\qquad
 \KL(\rho\Vert\sigma)\le 2\delta+R(\delta),\label{eq:d}\\
 \|\rho-\sigma\|_1&\le \sqrt{2N(2\delta+R(\delta))},\label{eq:p}\\
 \W(P,C_\sigma)&\le
 \frac{8\sqrt{\delta}+8\delta/\pi}{N}+\frac{\pi}{N}\|\rho-\sigma\|_1 .\label{eq:w}
\end{align}
Here $P$ in \eqref{eq:w} means its unordered image. In particular the errors in \eqref{eq:p} and \eqref{eq:w} are $O_N(\sqrt{\delta})$ as $\delta\downarrow0$. No separation of the Poisson parameters or lower bound on $\rho$ is required.
\end{theorem}
For one particle the global $L^1$ stability estimate for logarithmic HLS was already stated by Carlen \cite[\S7, p.~19, after Cor.~7.1]{Car25}. Theorem~\ref{thm:density} treats the density and the configuration law together for every $N$, with no separation condition on the parameters.

\begin{theorem}[Stability of the full law at $\beta=2$]\label{thm:joint}
If $P$ has a joint density with finite entropy, set
\[
 t=2\E_P H+\Ent(P)-D(\rho)+N\log(2\pi)+\log N!.
\]
If $2At<1$, a basic $\sigma$ and its determinantal equality law $Q_\sigma$ from Theorem \ref{thm:T} satisfy
\[
 D(\rho-\sigma)\le R(t),\qquad \KL(P\Vert Q_\sigma)\le t+R(t).
\]
Thus even the labelled law has $L^1$ error at most $\sqrt{2(t+R(t))}$.\end{theorem}
\proofhead{One particle}
For $N=1$ the logarithmic HLS deficit is $2\delta$. The coefficient $1/4$ in the one-dimensional statement of \cite[\S7, p.~19, after Cor.~7.1]{Car25} gives $\inf_\sigma\|\rho-\sigma\|_1^2\le8\delta$ over the basic densities. This bound holds globally and has the same leading constant as \eqref{eq:p}.

We use the dual form of the Toeplitz argument credited to Widom by Osgood, Phillips and Sarnak \cite[p.~178]{OPS88}. It also controls relative entropy. Transport to the circle and centre by a M\"obius map \cite[Cor.~6, $n=2$]{Lau20}. Write $\dd\omega=\dd x/(2\pi)$, $\rho_0$ for the centred density, $f=2\pi\rho_0$, $h=\int f\log f\dd\omega$ and $u=4U^{\rho_0}$. Diagonalise the Gram matrix of $1,z$ for $e^u\dd\omega$ by a unitary change of basis to $g_1,g_2$. Centring gives $\int |g_j|^2 f\dd\omega=1$, and $\sum_j |g_j|^2=2$. Jensen's inequality on $\{f>0\}$ and \eqref{eq:szego} give
\[
 2(4D(\rho_0)-h)
 =\sum_{j=1}^2 \int |g_j|^2 f(u-\log f)\dd\omega
 \le \log D_2(e^u) \le 4D(\rho_0),
\]
where the last step uses Lemma~\ref{lem:pot}. Thus $h\ge2D(\rho_0)$. Since $2\delta=h-D(\rho_0)$, we have $h\le4\delta$ and $D(\rho_0)\le2\delta$. Pulling the uniform law back to $\sigma$ gives $\KL(\rho\Vert\sigma)\le4\delta$ and $D(\rho-\sigma)\le2\delta$, since the Jacobian terms in \eqref{eq:conf} cancel on differences of equal mass. Pinsker's inequality gives the stated $L^1$ estimate. For one particle, coupling the common mass identically gives $\W(P,C_\sigma)\le(\pi/2)\|\rho-\sigma\|_1$.

\subsection{Removing one unit of degree at a time}\label{sec:lift}
We first work on the circle. We use the conformal centring and degree reduction of Deng, Sun and Wei \cite[Lem.~4.1 and (4.27)--(4.32)]{DSW}. We iterate on a quotient and estimate its real phase. For an absolutely continuous map $v:\T\to S^1$ write
\[
 d(v)=\sum_{k<0}|k|\,|\hat v(k)|^2,\qquad
 E(v)=\sum_k |k|\,|\hat v(k)|^2 .
\]
We use the same $E$ for real traces. For finite $E$ the degree is $\sum_k k|\hat v(k)|^2$. Indeed, Poisson regularisation converges uniformly and its derivative converges in $L^1$. Integrate $\overline{v_r}v_r'/i$ against normalised measure and take the limit. Even if one initially knows only $d(v)<\infty$, the same argument and monotone convergence of the positive-frequency part give $E(v)=\deg(v)+2d(v)$. The harmonic extension $V$ satisfies
\[
 E(v)=(2\pi)^{-1}\int_{\Disc}|\nabla V|^2\dd A .
\]
This follows mode by mode. Conformal precomposition by a disk automorphism preserves this integral and the degree, and hence $d(v)$.

Suppose $\deg(v)>0$. The extension $V$ has a zero $a$ in $\Disc$, since otherwise $V/|V|$ would extend a map of nonzero degree to the disk. Take a disk automorphism $\varphi$ carrying $0$ to $a$. The boundary function $w=v\circ\varphi$ has mean zero. Consequently
\[
 d(w/z)=\sum_{k\le0}(1-k)|\hat w(k)|^2
       =d(w)+\sum_{k<0}|\hat w(k)|^2\le 2d(w).
\]
Undo the precomposition. This divides $v$ by a Blaschke factor with zero $a$, reduces its degree by one and at most doubles $d$. No monotonicity of the phase is needed at subsequent steps.

Start at $u(x)=\exp(2\pi i\int_0^x\rho)$, of degree $N$. If $d(u)\le s<1/(2A)$, after $N$ steps we have a degree-$N$ Blaschke product $B$ and a degree-zero map $v=u/B$ with
\[
 e=E(v)=2d(v)\le 2As .
\]
Write $\sigma=(\arg B)'/(2\pi)$ for the corresponding basic density, where the derivative is that of a local argument. For every $a\in\Disc$, applying Parseval after sending $0$ to $a$ gives $1-|V(a)|^2\le e$ since the squared norms of the nonconstant modes sum to at most their energy. If $e<1$, $V$ has a continuous argument on the closed disk. Its boundary trace $\psi$ satisfies
\[
 E(\psi)\le\frac1{2\pi}\int_{\Disc}|\nabla\arg V|^2\dd A
       \le \frac{e}{1-e}
\]
by the Dirichlet principle and $|\nabla\arg V|\le|\nabla V|/|V|$. The trace is an absolutely continuous lift since it differs by a constant from the integrated phase difference. In particular $\psi'=2\pi(\rho-\sigma)$. By polarisation using $\rho+\sigma$, the Fourier formula for the log kernel now gives
\[
 D(\rho-\sigma)=\sum_{k\ge1}\frac{|\int e^{-ikx}(\rho-\sigma)\dd x|^2}{k}
 =\sum_{k\ge1}k|\hat\psi(k)|^2=\tfrac12 E(\psi)\le R(s).
\]
This estimates the lift of the \emph{quotient} $u/B$. An additive estimate on $u-B$ in the homogeneous half-Sobolev seminorm cannot in general be uniform in the positions of the poles \cite[Thms.~1.4--1.5]{DSW}. The trace bound above follows also by Dirichlet minimisation on disks of radius $r<1$, followed by uniform boundary convergence and Fatou's lemma as $r\uparrow1$.

\subsection{From the lift to the density and the joint law}\label{sec:bo}
By Theorem \ref{thm:L}(c),
$\delta=\sum_{m\ge1}m^{-2}d(u^m)+\GG(P)$ with both contributions nonnegative. Thus $d(u)\le\delta$ and $\GG(P)\le\delta$. Apply Section \ref{sec:lift} with $s=\delta$.

For \emph{any} basic $\sigma$ put $U^\sigma=\int\ell(\cdot,y)\sigma(y)\dd y$ and $w=e^{2U^\sigma}$. For this weight the finite Szeg\H o inequality is an equality, $\log D_N(w)=D(\sigma)$, with $D_N$ the normalised Toeplitz determinant. Its model-space kernel satisfies $w(x)K_w(x,x)=2\pi\sigma(x)$. Hadamard's inequality in Section \ref{sec:proofL} therefore gives
\[
 -2\E_P H\le D(\sigma)+\int\rho\log(2\pi\sigma)-2\int\rho U^\sigma .
\]
Moving terms gives $\KL(\rho\Vert\sigma)\le 2\delta+D(\rho-\sigma)$, proving \eqref{eq:d}. Apply Pinsker's inequality to the two densities divided by $N$ to obtain \eqref{eq:p}.

\subsubsection*{The determinantal temperature}
Let $Q_f$ be the normalised law proportional to $\exp(-2H+2\sum_i U^f(x_i))$ for any admissible density $f$ on the circle. Its normalising factor is $N!(2\pi)^N D_N(e^{2U^f})$. Direct substitution for $f=\rho$ and for a basic $\sigma$ yields
\begin{align*}
 t &= \KL(P\Vert Q_\rho)+D(\rho)-\log D_N(e^{2U^\rho}),\\
 \KL(P\Vert Q_\sigma)&=t+D(\rho-\sigma).
\end{align*}
We claim that $d(u)\le D(\rho)-\log D_N(e^{2U^\rho})$. First take a smooth $\rho$. With $a=e^{2U^\rho}$, put
\[
 L(z)=\sum_{k\ge1}\frac{\int e^{-ikx}\rho(x)\dd x}{k}z^k,\quad
 a_+=e^L,\quad a_-=e^{\bar L},\quad b=a_-/a_+ .
\]
Then $a=a_-a_+$, $\widehat{\log a}(0)=0$ and $u=c z^N\bar b$ on the boundary for some $|c|=1$, by differentiation of the phase. The Geronimo--Case and Borodin--Okounkov identity in B\"ottcher and Widom \cite[Thms.~1.1--1.2 and Section~3]{BW} gives
\[
 D_N(a)e^{-D(\rho)}=\det(I-K),\qquad K=\Pi_N \mathcal H(b)\mathcal H(b)^* \Pi_N ,
\]
where $\mathcal H(b)_{ij}=\hat b(i+j-1)$ for $i,j\ge1$ and $\Pi_N$ removes the first $N$ coordinates. In their notation the second symbol is $1/b=\bar b$, so the second Hankel factor is $\mathcal H(b)^*$, and the geometric mean of $a$ is one. This positive trace-class operator is a contraction since $|b|=1$ and the Hankel operator is a compression of multiplication composed with reflection. The determinant is positive. Hence
\[
 -\log\det(I-K)\ge\tr K=\sum_{k>N}(k-N)|\hat b(k)|^2=d(u).
\]
For admissible $\rho$ apply the smooth inequality to its Poisson averages. Their potentials are uniformly bounded and converge almost everywhere since the potentials are Poisson averages of the bounded potential in Lemma \ref{lem:pot}. Thus the determinants converge. The energies converge by the Fourier series and the phases converge uniformly by $L^1$ convergence. Fatou's lemma gives the claim. Apply Section \ref{sec:lift} with $s=t$ and use the second entropy identity. This proves Theorem \ref{thm:joint} on the circle.

\subsection{Coupling the particle configurations}\label{sec:matching}
Write $\mu=\dd x/(2\pi)$ and let $J(x,y)$ be the variance of the count on the oriented arc $[x,y)$ minus $b(q)$, where $q$ is its expected count and $b(q)=\{q\}(1-\{q\})$. It is symmetric by passage to complements. The window formula in Section~\ref{sec:exact}, with kernel at least $1/4$ on arcs up to length $\pi$, gives
\[
 j=\iint J\dd\mu\dd\mu\le 4\GG(P)/\pi^2 .
\]
Choose a cut $z$ with $\int J(z,x)\dd\mu(x)\le j$. In the cut coordinate write $q_x=\int_{[z,x)}\rho$, $r_x=\{q_x\}$, and $Y_x=n_{[z,x)}-\lfloor q_x\rfloor$. Then
$\E Y_x=r_x$ and $\E[Y_x(Y_x-1)]=J(z,x)$. Clip $Y_x$ to $V_x=\mathrm{1}_{\{Y_x\ge1\}}$. Since $Y_x$ is integer,
$\E\int|V-Y|\dd\mu\le j/2$.

Order the locations by decreasing $r_x$, breaking ties by increasing cut coordinate. Their rank $R_x=\mu\{r>r_x\}+\mu\{y<x:r_y=r_x\}$ is uniform under $\mu$. Indeed each positive-mass level fills its full rank interval uniformly, and the remaining levels obey the continuous distribution transform. For $x$ preceding $y$ in this rank order, $L=Y_y-Y_x$ has mean $h=r_y-r_x\in(-1,0]$. Up to an integer constant it counts the arc $[x,y)$, including when that arc wraps. Hence $\mathrm{Var}(L)=J(x,y)-h(1+h)$ and
\[
 \Pr(V_x=0,V_y=1)\le\tfrac12\E[L(L+1)]=J(x,y)/2.
\]
The expected measure of such inverted pairs is at most $j/4$ by symmetry. Put $M=\int V\dd\mu$ and $W_x=\mathrm{1}_{\{R_x<M\}}$. The two disagreement sets of $W,V$ have equal measure $\lambda$ and every pair from the first ($W=1$) to the second is inverted. Thus $\E\lambda^2\le j/4$ and $\E\int|W-Y|\dd\mu\le\sqrt j+j/2$.

Rank the random mass $M$ in decreasing order, breaking ties with an independent variable $T$ uniform on $(0,1)$. With $M'$ an independent copy, $U=\Pr(M'>M\mid M)+T\Pr(M'=M\mid M)$ is uniform. All values $M>R_x$ precede the remaining values, and the boundary rank has probability zero. Thus for fixed $x$, $W_x=\mathrm{1}_{\{U<\Pr(M>R_x)\}}$ almost surely. Therefore
\[
 \E|W_x-\mathrm{1}_{\{U<r_x\}}|=|\E W_x-r_x|\le\E|W_x-Y_x|.
\]
Adding back the floors, the target counts $\lfloor q_x\rfloor+\mathrm{1}_{\{U<r_x\}}$ are those of the common quantile shift $U,U+1,\ldots,U+N-1$ for $\rho$. Endpoint ties are null by Fubini. This unordered law $C_\rho$ is independent of the cut. Matching in increasing order, the sum of distances on the cut interval equals the integral of the absolute count difference, by counting crossings of each location. Arc distances can only be shorter. Thus
\[
 \W(P,C_\rho)\le(2\pi/N)(2\sqrt j+j).
\]
Use the same shift for $C_\rho,C_\sigma$. Their expected absolute prefix difference is $|q_x^\rho-q_x^\sigma|\le\|\rho-\sigma\|_1/2$ by monotonicity and equal mass. The triangle inequality now gives \eqref{eq:w}.

\emph{Line.} Pull back by the Cayley map. The two deficits are invariant by Section \ref{sec:pre}. The additive one-body terms in the kernel cancel in $D(\rho-\sigma)$ by zero mass. Relative entropy and $L^1$ are invariant under a common change of variables. The equality laws correspond, giving both results in the stated metric.

\subsection{What replaces equality at low temperature?}\label{sec:separation}
For fixed $\beta>2$ write the deficit in Theorem \ref{thm:T} as
\[
 F_\beta(P)=t+(\beta-2)\delta .
\]
Section \ref{sec:T} proves nonattainment for $N\ge2$ and exhibits one minimising sequence. The following gives a criterion for \emph{all} such sequences, including the labelled laws. Throughout, $N$ and $\beta$ are fixed.

\begin{theorem}[Separation of profiles]\label{thm:sep}
Fix $\beta>2$. Let $P_n$ be joint densities with admissible intensities, finite energy and finite entropy. Then $F_\beta(P_n)\to0$ if and only if there are basic densities $\sigma_n=\sum_{j=1}^N p_{a_{jn}}$ on the circle such that
\begin{equation}
 \KL(P_n\Vert Q_{\sigma_n})\longrightarrow0,\qquad
 \left|\frac{a_{jn}-a_{kn}}{1-\overline{a_{kn}}a_{jn}}\right|
 \longrightarrow1\quad(j\ne k).
 \label{eq:crit}
\end{equation}
Here $p_a(x)=(1-|a|^2)/(2\pi|e^{ix}-a|^2)$. On the line take the corresponding Cauchy profiles with upper half-plane parameters $z_{jn}$. The separation condition becomes $|z_{jn}-z_{kn}|/|z_{jn}-\overline{z_{kn}}|\to1$. This permits separation by scale as well as by position. In both settings $\|\rho_n-\sigma_n\|_1\to0$. When $N=1$ the separation condition is empty.
\end{theorem}

It suffices to prove the criterion on the circle. The Cayley map preserves the two deficits and the relative entropy of the joint laws. It carries each $Q_\sigma$ to its circle counterpart by the Jacobian computation in Section~\ref{sec:thermal}. Substitution of $a=(1+iz)/(1-iz)$ identifies the two separation ratios, and the $L^1$ distance is invariant under this change of variables.
\subsubsection*{Two exact identities}
Fix a basic $\sigma$ with Blaschke product $B$. Normalise its model kernel by putting, for $\xi=e^{ix},\eta=e^{iy}$,
\[
 C(x,y)=\frac{1-B(\xi)\overline{B(\eta)}}{1-\xi\bar\eta}
 \frac{1}{2\pi\sqrt{\sigma(x)\sigma(y)}},\qquad
 d_\sigma(X)=\det[C(x_i,x_j)]_{i,j=1}^N .
\]
Use the continuous value $C(x,x)=1$. This is a Gram matrix of unit vectors, so $0\le d_\sigma\le1$. By Section \ref{sec:pre} the phase factors cancel in its determinant, giving
\[
 d_\sigma(X)=
 \frac{e^{-2H(X)+2\sum_i U^\sigma(x_i)-D(\sigma)}}
 {(2\pi)^N\prod_i\sigma(x_i)},\qquad
 Q_\sigma(X)=\frac{d_\sigma(X)}{N!}\prod_i\sigma(x_i).
\]
Taking logarithms and expectations gives
\begin{align}
 2\delta+D(\rho-\sigma)&=\KL(\rho\Vert\sigma)+\E_P[-\log d_\sigma],\label{eq:shad}\\
 t+D(\rho-\sigma)&=\KL(P\Vert Q_\sigma).\label{eq:joint}
\end{align}

\subsubsection*{Necessity}
Both $t_n$ and $\delta_n$ tend to zero by nonnegativity. For all large $n$, Theorem \ref{thm:joint} gives basic $\sigma_n$ with $D(\rho_n-\sigma_n)\to0$ and $\KL(P_n\Vert Q_{\sigma_n})\to0$. Equation \eqref{eq:shad} implies $\E_{P_n}(1-d_{\sigma_n})\to0$. By Pinsker, the same holds under $Q_{\sigma_n}$.

For $N\ge2$ the first two coordinates under $Q_\sigma$ have joint density
\[
 \frac{\sigma(x)\sigma(y)}{N(N-1)}(1-|C(x,y)|^2).
\]
Indeed $\sqrt{\sigma(x)\sigma(y)}C(x,y)$ is a rank-$N$ projection kernel for $\dd x$. Expand its two determinants of basis evaluations and integrate out $N-2$ variables by orthonormality.

Gram--Schmidt, starting with this pair, gives $d_\sigma(X)\le1-|C(x_1,x_2)|^2$. Hence
\[
 \E_{Q_\sigma}(1-d_\sigma)\ \ge\
 \frac{1}{N(N-1)}\iint \sigma(x)\sigma(y)|C(x,y)|^2(1-|C(x,y)|^2)\dd x\dd y .
\]
The right side is invariant under simultaneous disk automorphisms of the poles and the boundary. Indeed the Poisson measures push forward, $B$ changes by precomposition with the inverse and a constant phase, and the squared chordal distance transforms by the product of the two boundary derivatives. The factors therefore cancel in $|C|$.

If separation fails, pass to a subsequence and move one pole to zero so that another stays in a compact subdisk. Pass again so that every pole converges in the closed disk. Away from finitely many limiting boundary points, the boundary factors for escaping poles converge smoothly to unimodular constants. Thus $\sigma$ and $C$ converge locally there, off the diagonal, to those of a product of degree at least two. Its density is positive. Distinct evaluation vectors cannot be proportional since the model space contains both $1/Q$ and $z/Q$ for the common zero-free denominator $Q$. By continuity near a diagonal point we can therefore find two disjoint closed arcs of positive length on whose product the limiting $|C|$ stays strictly between zero and one. The displayed lower bound stays bounded away from zero, a contradiction.

\subsubsection*{Sufficiency}
Assume \eqref{eq:crit}, suppress $n$, and write $K=\KL(P\Vert Q_\sigma)$. Selecting one coordinate uniformly gives $\KL(\rho\Vert\sigma)\le NK$ by data processing, proving also the marginal claim. Apply the entropy variational bound to truncations of $-\tfrac12\log d_\sigma$ and take limits to get
\[
 \E_P[-\log d_\sigma]\le2K+2\log I,\qquad
 I=\E_{Q_\sigma}d_\sigma^{-1/2}
   =\frac1{N!}\int \sqrt{d_\sigma}\prod_i\big(\sigma(x_i)\dd x_i\big) .
\]
We show $I\to1$. Expand the product as a sum over $N^N$ label assignments. For any pair of distinct labels, $\int\sqrt{p_{a_j}p_{a_k}}\to0$ by moving one pole to zero. The other approaches the boundary, and its measure concentrates in a short arc, where Cauchy--Schwarz bounds the overlap by the square root of the uniform mass of that arc. The complementary contribution vanishes as the pole escapes. Thus at a point drawn from profile $j$, $p_{a_j}/\sigma\to1$ in probability, by Markov's inequality on the square roots of the ratios.

Telescoping $1-B(\xi)\overline{B(\eta)}$ factor by factor gives unit Gram vectors for $C$ whose $j$th coordinate has squared modulus $p_{a_j}/\sigma$. Each sampled row approaches its assigned coordinate axis up to phase. The Gram determinant is continuous and unchanged by these phases. On coordinate axes it equals one for distinct labels and zero otherwise. Hence $d_\sigma$ converges in probability to the indicator that all labels differ. Exactly $N!$ assignments survive, giving $I\to1$ by boundedness. Equations \eqref{eq:shad}--\eqref{eq:joint} and $D(\rho-\sigma)\ge0$ give $\delta,t\to0$, as required.

The same expansion shows that $Q_\sigma$ approaches the symmetrised product of the individual profiles in $L^1$. For each assignment integrate the absolute difference between $d_\sigma$ and the distinct-label indicator. Each term tends to zero. Thus $P$ also approaches this product in $L^1$ by Pinsker.

\section{Relation to earlier work}\label{sec:prior}
Our searches were limited. We found no earlier statement of the sharp bounds in this generality. Two questions about unpublished work remain, as discussed below.

\subsection{Logarithmic and Coulomb interactions}
Lieb \cite[abstract]{Lieb79} and Lieb and Oxford \cite[pp.~427--428, (5)--(7)]{LO81} bounded the indirect Coulomb energy in three dimensions. In the probability formulation of \cite[(2), (3), (7)]{LLS22}, for $N$ unit charges with summed density $\rho\in L^{4/3}(\R^3)$, their inequality reads

\[ \E\sum_{i<j}\frac1{|x_i-x_j|}-\frac12\iint\frac{\rho(x)\rho(y)}{|x-y|}\dd x\dd y\ \ge\ -C\int_{\R^3}\rho^{4/3}\dd x .\]
The best $C$ remains unknown. Lieb and Oxford obtained $1.68$ \cite[p.~433, (26)--(27)]{LO81}. Later numerical bounds include $1.6358$ \cite[p.~3076, (10)--(15) and the following paragraph]{KH99} and $1.58$ \cite[(7), \S5]{LLS22}. A recent preprint reports an upper bound below the ion-sphere value $\tfrac9{10}(4\pi/3)^{1/3}$ \cite[Thms.~1--2, p.~7]{Pal26}. Our sharp constant concerns the one-dimensional logarithmic kernel.

\emph{Lieb--Oxford inequalities in dimension one.} Di Marino's 2016 conference abstract \cite[p.~2]{DM16} announces asymptotic exactness in one dimension as $N\to\infty$. It specifies neither the interaction nor a finite-$N$ formula. For $|x|^{-s}$, $0<s<1$, Lewin, Lieb and Seiringer \cite[Rem.~2.4 and ref.~19]{LLS17} refer to work by Di Marino in preparation in 2017. They again cite work in preparation in 2019 \cite[after Thm.~19, ref.~40]{LLS23}. Their uniform-gas computation gives the lower bound $|\zeta(s)|$ on the best constant \cite[(76) and the following paragraph]{LLS23}.

The Banff report \cite[p.~5]{BIRS19} mentions work in progress in dimension one. In the recorded talk \cite[16:25--19:45]{DM19}, Di Marino discusses the uniform electron gas limit and mentions unpublished one-dimensional computations. At 28:30--30:20 he discusses inverse powers and the variation of the transport cost at fixed $N$. We found no statement of a sharp finite-$N$ inequality for $-\log|x|$ in the recording. Laestadius and Faulstich \cite[\S III.B, p.~6, ref.~33]{LF20} mention a related result of Di Marino for homogeneous inverse powers in the strictly correlated setting. Di Marino and Lelotte \cite[Thm.~1]{DML26} prove compact support of fixed-$N$ minimisers, if they exist, for $0<s<d$. The scope of Di Marino's unpublished work remains uncertain.

Non-sharp inequalities in dimension one for convex approximations to the Coulomb potential are in \cite{LF20}, and non-sharp logarithmic ones in dimension two in \cite[Prop.~3.8]{LNSS15}. For exchange energies in dimension three it is conjectured that the one-particle constant is optimal, and a recent preprint \cite{Li26} comes within $2.3\cdot10^{-5}$ of it. Proposition \ref{prop:exch} is the analogous sharp statement for the logarithm in dimension one.

\emph{Large $N$.} Sandier and Serfaty \cite[eq.~(1.27)]{SS15} find, for the logarithmic gas in an external potential with equilibrium density $m_0$, the next order energy $-\int m_0\log(2\pi m_0)$. This is twice the entropic part of \eqref{eq:L} per particle, and it shows that the constant $\log2\pi$ is the right one as $N\to\infty$. Their theorem is asymptotic and concerns the equilibrium density. Theorem \ref{thm:L} has no error term and holds at every admissible density. At positive temperature the corresponding expansion is due to Lebl\'e and Serfaty \cite[Cor.~1.1]{LS17}.

\subsection{Determinants, transport and the deficit}

Wagner \cite[Thm.~4 and Section~5]{Wag89} used the Vandermonde determinant and Hadamard's inequality to bound $\prod|x_i-x_j|$ for points on the sphere. For given density the energy is minimised by the comonotone law. For costs $\sum_{i<j}f(x_i-x_j)$ on $\R$ with $f\ge0$ even, and convex and non-increasing on $[0,\infty)$, for densities without atoms and with finite minimal cost, this is a theorem of Colombo, De Pascale and Di Marino \cite[Thm.~1.1 and Remark~4.1]{CDD15}. If $f$ is strictly convex on $[0,\infty)$, the optimal symmetric law is unique. The sign-changing logarithm on the whole line lies outside these hypotheses. Gerolin, Kausamo and Rajala \cite[remark after Thm.~6.1]{GKR19} note that, for absolutely continuous marginals and strictly convex decreasing $f$ with $f(0+)=+\infty$, the theorem extends to costs that are unbounded below, under a moment condition, and sketch the argument. The logarithm satisfies these hypotheses at every admissible density.

Carvalho Corso \cite[Def.~2.1, Thm.~2.2 and (2.3), pp.~3--4]{Corso26} gives a more general criterion that includes the logarithmic cost on the circle. Indeed $-\log r$ is convex and decreasing on $(0,2]$, with value $+\infty$ at zero. The required finiteness for every nonatomic probability measure follows by taking cyclic quantiles spaced $1/N$ apart in mass. Short arcs have uniformly small mass, so consecutive points stay a positive distance apart for fixed $N\ge2$. Symmetrising our law gives common marginal $\rho/N$. Thus optimality of the cyclic plan follows from that theorem, and transfers to the line under our moment assumptions. For four points in cyclic order Ptolemy's theorem gives $d_{13}d_{24}=d_{12}d_{34}+d_{14}d_{23}$ for the chords, so the ordering of the costs is strict when the four points are distinct. In the parametrisation by $[0,2\pi]$ used there the two end points coincide on the circle, and strictness fails at them. We therefore do not deduce uniqueness from the clause of that theorem on strict costs. Section~\ref{sec:exact} proves directly that the unordered configuration is unique, and computes the excess energy of an arbitrary law.

\emph{Level sets of Blaschke products.} Ga\'al, Nagy, Nagy-Csiha and R\'ev\'esz \cite{GNNR20} prove that the solution sets of $B(e^{ix})=\lambda$, for all $\lambda$ of modulus one, are the global minima of the logarithmic energy in the field of $N-1$ pairs of charges at the critical points of $B$ and their reflections (if $B'(0)\ne0$). This is a variational description of the same configurations. It does not involve densities. It is related to Theorem \ref{thm:disc}.

\emph{The exact deficit.} Martino, Mazowiecka and Schikorra \cite{MMS26} study the energies $\iint|u(x)-u(y)|^p|x-y|^{-2}$ of maps $u:\T\to\T$ of degree $d$ and show, for $1<p<4$, that they are minimal exactly for Blaschke products. Their deficit formula is a sum over the powers $u^n$ of the quantities $\sum_{k<0}|k||\widehat{u^n}(k)|^2$. With $u=e^{2\pi iF}$ our deficit $\sum_mm^{-2}N_-(m)$ has the same structure, with weights $m^{-2}$. In their problem the integrals converge. Here they diverge logarithmically, and the entropy term comes from this divergence. For stability see \cite[Lem.~2.11]{MMS26} and the precise hypotheses in \cite[Thms.~1.3--1.5]{DSW}. The latter higher-degree local estimate for the homogeneous half-Sobolev distance to a Blaschke product assumes proximity to a family with poles in a fixed compact subset of the disk. In Section \ref{sec:lift} we control the phase of a quotient instead.

\emph{One-particle stability.} Carlen and Figalli \cite[Thm.~1.9]{CF11} obtained a quantitative logarithmic HLS estimate in the plane under additional bounds. Carlen \cite[Thm.~1.3 and \S7, pp.~18--19]{Car25} proved a quadratic $L^1$ estimate in the plane and stated its one-dimensional counterpart on the line and circle. The latter concerns the density estimate for $N=1$ in Theorem~\ref{thm:density}. In the dual circle inequality, Osgood, Phillips and Sarnak \cite[(5), p.~152]{OPS88} imposed the vanishing of the first Fourier mode of $e^u$. They credit Widom \cite{Wid88} with the Toeplitz determinant argument \cite[end of \S2, p.~178]{OPS88}. Chang and Hang \cite[Thm.~6.1, (6.1), p.~16]{CH20} give a variational proof for the first $m$ modes and classify equality. For a vanishing first mode, Peteranderl, Wei and Wu \cite[Lem.~4.1]{PWW26} bound an entropy-type distance to the extremals by the deficit, also with Toeplitz determinants.

For maps from $\R^2$ to $\Sph^2$, Deng, Sun and Wei \cite[Thms.~1.4--1.5]{DSW2} give a local gradient estimate near compact families modulo conformal changes of variables and show why a uniform estimate by one harmonic map fails in degree two. For maps between two-spheres, Rupflin \cite[Thm.~1.1, (1.4)--(1.5)]{Rup23} obtains quantitative approximation by a collection of rational maps on a partition, with a logarithmic loss in the squared gradient error. Our estimate controls the density and the law of the points by lifting a quotient of circle maps.

\subsection{Free energy and deviation bounds}

For $\beta=2$ the dual form of \eqref{eq:Tp} is Szeg\H o's inequality at finite $N$. Gorbunov \cite[Cor.~1.3]{Gor25} proves for $\beta\le2$, every $N$ and every real $f$ with $\sum_k|k||\hat f(k)|^2<\infty$ that
$\E_{\beta/2}\,e^{\sum f(x_j)}\le\exp\bigl(N\hat f(0)+\frac2\beta\sum_{k\ge1}k|\hat f(k)|^2\bigr)$, where $\E_{\beta/2}$ is expectation in the circular $\beta$-ensemble. For bounded $f$ this is the constant probability weight case of Proposition~S1.1, with $\phi=2f/\beta$ and $p=1/(2\pi)$. On the two-sphere, Fang \cite[Conj.~5.2, (5.2), p.~11]{Fang04} proposed a multiparticle Moser--Trudinger inequality. Berman \cite[Cor.~3, p.~7, and Thm.~20, (4.5), p.~28]{Ber09} proved a stronger sharp bound and gave its probabilistic form for the spherical determinantal ensemble. Berman's planar deviation bounds \cite[Thms.~1.1--1.2]{Ber19} include an error depending on the potential.

\emph{Real-line deviations.} In \cite[\S8.6, pp.~53--54, Thm.~8.12]{Ber19}, Berman announces finite-$N$ exponential moment estimates on the line. His parameter $b$ is our $\beta/2$, since the Vandermonde exponent is $2b$. He identifies the threshold $b=1$ and the entropy coefficient $1/b-1$, which becomes $1-b$ on multiplication by $b$. His estimates compare two equilibrium free energies or use the Dirichlet integral of a harmonic extension, with an error depending on the reference field. The equilibrium functional in his (1.10) contains no entropy of the trial density. In Corollary~\ref{cor:Z}, that entropy occurs inside the variational problem when $b<1$. Theorem~\ref{thm:one} treats each joint density with its own summed marginal and gives an explicit sharp constant and all equality cases. These conclusions are not stated in Theorem~8.12. Berman cites \emph{Sharp deviation inequalities for random matrices} as reference~20, distinct from Part~II in reference~18. We could not locate a public copy.\footnote{\small The printed error on p.~53 of \cite{Ber19} is $-\log Z_{N,b}[(N+p)\phi]_{\R}/(bN(N+p))+F_{\R}(\phi)+\log N!$ with $p=1/b-1$. Adding a constant $a$ to $\phi$ increases each of the first two terms by $a$, using (1.10) for the second. The expression as printed therefore cannot be $o(1)$ for both fields when $a\ne0$. We use no error estimate from that announcement.}

The available sources leave open the precise scope of Di Marino's unpublished computations and Berman's announced proof. We make no claim of priority over either work.

\section{Further questions}
For fixed $N$ the stability estimates of Theorems~\ref{thm:density} and~\ref{thm:joint} are explicit. How much of their dependence on $N$ is necessary? Below two, Theorem~S9 determines $\epsilon_*$, but the constant $c$ of Theorem~S8 is known only for small unspecified thresholds. Find an explicit constant for each threshold $\epsilon<\epsilon_*$, and the optimal rate at which the relative entropy of centred laws can grow as the deficit approaches $\epsilon_*$. For $\beta>2$, can one bound the partition function in an external field for every $N$ while retaining the correct terms of orders $N\log N$ and $N$? A related question is whether Proposition~\ref{prop:ground} extends to the line when the equilibrium density has edges.

For each $N\ge4$, Conjecture~S1 on independent weights remains open for general inputs outside the two $N$-dependent intervals of Theorem~S7. Proposition~S1.2 covers a family of rational weights throughout $0<\beta<2$. The supplement also treats one-dimensional power laws and the logarithmic interaction in the plane.

\section{Scope of the formal proofs}\label{sec:lean}
The companion files \cite{archive} use Lean 4.37.1 and Mathlib revision \code{58f6e1abecd1}. The archive also contains the interval programs of the supplement with their logs. We distinguish the static inequality from the free-energy inequalities, where the entropy of the joint law enters.

\proofhead{Static energy}
In \code{LogGas}, the declarations \code{theoremL_line} and \code{theoremL_circle} prove \eqref{eq:L} for admissible densities with almost surely distinct particles and integrable interaction energy. Both statements sum over ordered pairs, giving twice \eqref{eq:L}. The proof uses a phase shift in the comonotone configuration. The sharpness examples are a uniformly rotated regular polygon and its image on the line. The library also proves the discriminant inequalities \eqref{eq:discR} and \eqref{eq:discT}.

\proofhead{Positive temperature}
In \code{Thermal}, \code{line_free_energy} and \code{circle_free_energy} prove \eqref{eq:T} and \eqref{eq:Tp}, including extended integrals. The declarations \code{line_optimal} and \code{circle_optimal} prove optimality of the constants. For every $N\ge1$ and $\beta>0$, \code{line_free_energy_eq_iff} and \code{circle_free_energy_eq_iff} give the criterion \eqref{eqmodel} with $\gamma\le1$ or $N=1$, using the Cayley chart for the line. The declaration \code{realize_profiles} gives the mass, summed marginal and attainment for each permitted list, including repetitions at $\beta=2$. The common-parameter transport is \code{Mobius.one_pushforward}.

\proofhead{Stability below two}
Theorem~S8 is formalised in \code{Thermal.Stability} for finite joint entropy and interaction. Here, as in Section~S5 of the supplement, $F$ is the deficit in \eqref{eq:Tp}. On the circle, $K$ is the relative entropy of $P$ with respect to the circular $\beta$-ensemble, and $M$ is that of $\rho$ with respect to the uniform density of mass $N$. The pair $(P,\rho)$ is centred if $\int e^{ix}\rho(x)\dd x=0$. For each $N$ and $\gamma$ the declaration \code{centred} gives one constant $c>0$ such that $c(K+M)\le F$ and $cK\le F\le K$ for every admissible centred pair $(P,\rho)$ with $F<c$. The deficit is unchanged under disk shifts by \code{CircleData.move}. A common rotation changes neither $F$ nor $K$, an elementary fact not stated in Lean. So the bounds hold in every centred frame. The declarations \code{circle_stability} and \code{line_stability} include the choice of frame and the $L^1$ estimate in the original coordinates. On the line the centred frame is taken after the Cayley map. Section~S5 of the supplement describes the second argument, which is the one used in Lean. That argument gives the existence of positive constants without values. The choice $c=\eta/2$, with $\eta$ from \textup{(S5.3)}, belongs to the first proof. Theorem~S9 on the critical threshold is not formalised.

\proofhead{Scope}
Lean proves the profile and normalised law criterion \eqref{eqmodel} in the circle chart. Passing to the geometric wording in Theorem~\ref{thm:one}, identifying the line profiles as Cauchy densities and writing the Gibbs law with the line kernel are explained in Section~\ref{sec:thermal}. The general static equality classification, the exact deficit, the equality cases of Lemma~\ref{lem:szego}, Corollary~\ref{cor:S} and Theorem~\ref{thm:disc}, the other results of Section~\ref{sec:cons} beyond the two discriminant inequalities, and the stability results of Section~\ref{sec:stab} are outside the formalisation. In the supplement only Theorem~S8 is formalised. The interval computations for Lemma~S2.14 are not part of the Lean files. The correspondence between the definitions in the formal proofs and the statements here requires independent review.

\section*{Contributions and use of AI}
Under Mohan Kolli's direction, Claude (Anthropic) developed the first manuscript with its proofs, the static Lean formalisation, the interval programs and the numerical tests. Codex (OpenAI) developed the all-temperature proof, formalised the free-energy bound and the equality criteria in Lean, developed the proofs on stability and on intervals for independent weights, and edited the two texts. Claude extended the stability proof below $\beta=2$ to every particle number. Codex simplified its energy estimate and developed a second proof of Theorem~S8 in Lean. Claude then determined the critical threshold, Theorem~S9. The literature was searched and read with AI tools. The scalar dilation argument of Llinares \cite[Thm.~2.1]{Ll} influenced the proof in Section~\ref{sec:thermal}. The operators of that proof come from the Dunkl and Calogero--Sutherland literature. No specialist has reviewed this work, and no person has compared the citations with the original sources.

\end{document}